\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage[letterpaper,margin=1in,top=1in,bottom=1in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!38!black,citecolor=blue!38!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: The Sharp Endpoint under Translations},pdfauthor={Fengyou Sun},pdfsubject={The Sharp Endpoint under Translations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}

\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\en}{\mathcal E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\mathfrak c}
\newcommand{\oD}{\overline D}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\av}{avg}
\DeclareMathOperator{\esssup}{ess\,sup}
\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[1]
\title[The sharp endpoint under translations]{Beyond the Halo Conjecture: The Sharp Endpoint under Translations}
\author{Fengyou Sun}
\date{}
\subjclass[2020]{Primary 42B25. Secondary 28A15, 46E30}
\keywords{Halo conjecture, differentiation bases, translation invariance, sharp coefficient, maximal operators}
\begin{document}
\raggedbottom
\begin{abstract}
We determine the sharp lower growth of the halo of a translation-invariant Busemann--Feller basis whose maximal operator fails weak type $(1,1)$. If the halo is finite at each finite argument, its lower asymptotic coefficient at order $t\log t/\log\log t$ is at least $2^d$ in $\R^d$. Every coefficient $K\ge 2^d$ occurs for both signs of differentiation in the native halo class. For each such $K$ we construct nested bases whose maximal operators agree pointwise on every indicator, even after any common restriction of the allowed diameters. Their halos have the prescribed equivalent for every nonempty restriction. Two of these bases differentiate the native class, while for the third a compactly supported member of that class has infinite upper derivative throughout the unit cube. We also exhibit finite positive differentiation error in the absence of recurrence and show how the growth obstruction can disappear without translation invariance.
\end{abstract}
\maketitle

\section*{Introduction}

De Guzm\'an's Halo Conjecture \cite{guzman,hagelstein} asks whether a Busemann--Feller density basis invariant under translations and positive dilations differentiates the class determined by its own indicator estimates. We retain all translations and allow the sizes of the regions to vary over prescribed sets. We ask how slowly the halo can grow when differentiation fails, and how much information about differentiation is supplied by the indicator maximal operator at each diameter.

Let $\B$ be a family of bounded nonempty open sets in $\R^d$ with arbitrarily small members through every point. Throughout, $\N=\{1,2,\ldots\}$. We use the Busemann--Feller convention that every point of $R\in\B$ may use its average. Write
\[
 \av_R f=\frac1{|R|}\int_R f,\qquad
 M_\B f(x)=\sup_{x\in R\in\B}\av_R|f|,\qquad
 \oD_\B f(x)=\lim_{\rho\downarrow0}
 \sup_{\substack{x\in R\in\B\\\diam R<\rho}}\av_R f .
\]
The upper derivative is used for real inputs. Weak type $(1,1)$ means $|\{M_\B f>\lambda\}|\le C\|f\|_1/\lambda$ for all $f\in L^1$ and $\lambda>0$. Differentiation means convergence of the shrinking averages to $f(x)$ almost everywhere. A density basis differentiates all indicators. For any family as above, define its global halo by
\[
 \Phi_\B(t)=\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>1/t\}|}{|E|}\quad(t>1),\qquad
 \Phi_\B(t)=t\quad(0\le t\le1).
\]
The inputs $E$ are Lebesgue measurable. Call $R$ \emph{active} on $E$ at level $\alpha$ if $\av_R\ind_E>\alpha$, and use the same strict inequality for a nonnegative function. The resulting superlevel set is a union of open regions. It has a countable subcover by these regions, so its measure is the supremum of the volumes of finite active unions. This applies to arbitrary subfamilies, including those with a diameter restriction.

We call $\{f:\int\Phi_\B(|f|)<\infty\}$ the \emph{native class}. A density basis is
\emph{positive} if it differentiates this class and \emph{negative} otherwise.

Translation invariance means that $R+u\in\B$ for every $R\in\B$ and $u\in\R^d$. We use \emph{full invariance} when all positive dilates are included as well. A translation-invariant basis is \emph{recurrent} if each finite list of its members has common positive dilates in the basis at arbitrarily small scale factors. This property allows gaps in the permitted sizes. Throughout, $\diam$ denotes Euclidean diameter, logarithms are natural unless a base is indicated, and $\log^+t=\max(0,\log t)$ for $t>0$ with $\log^+0=0$. A halo is doubling if $\Phi(2t)\le C\Phi(t)$ for all $t>0$ with a fixed finite $C$. We write $\cc=2^{\aleph_0}$. We use $\sim$ for a quotient tending to one and $\asymp$ for two-sided bounds by positive constants.

\smallskip\noindent\emph{The sharp order and its coefficient.}
Suppose $\B$ is translation invariant and $\Phi_\B(t)<\infty$ for all $t>1$. If $M_\B$ fails weak type $(1,1)$, then
\[
       \liminf_{t\to\infty}\frac{\Phi_\B(t)\log\log t}{t\log t}\ge 2^d .
\]
This includes every negative basis under consideration. Indeed, a weak $(1,1)$ estimate implies differentiation of $L^1$ by approximation with continuous functions, and $\Phi_\B(t)\ge t$ by testing a single region. Theorem~\ref{transgap} establishes the order by inserting a translate into a covering. Theorem~\ref{sharpcoefficient} obtains the constant by inserting several translates together. The gain comes from placing the input on their common intersection and measuring the entire union. At each $K\ge2^d$ the equivalent $Kt\log t/\log\log t$ is attained by bases of both signs.

\smallskip\noindent\emph{Tests at prescribed diameters.}
For $I\subseteq(0,\infty)$ restrict the supremum in $M_\B$ to members with diameter in $I$ and write $M_{\B,I}$ and $\Phi_{\B,I}$ for the resulting operator and indicator constant. The supremum over the empty family is zero. Theorem~\ref{exacthalo} gives one common halo unchanged by every one-sided diameter cutoff. Theorem~\ref{bandmain} and Corollary~\ref{bandK} give a stronger pointwise comparison for a new family. For every measurable $E$, every $x$ and every $I$,
\[
    M_{\B_0,I}\ind_E(x)=M_{\B_+,I}\ind_E(x)=M_{\B_-,I}\ind_E(x),
    \qquad \B_0\subset\B_+\subset\B_- .
\]
The first two bases are positive and the last is negative. The bases $\B_0$ and $\B_-$ can both be recurrent. At fixed $I$ the three numerical halos agree for all $t>1$. Their leading coefficient is the prescribed $K$ for every nonempty $I$. The proof preserves the observing point and the diameter when recovering an indicator average. The recovering region can depend on $E$, which leaves room for different behavior on functions with many levels.

\smallskip\noindent\emph{Error and multiplicity.}
We call bases analytically equivalent when their upper and lower extrema of signed averages agree for each locally integrable real input, each point and each strict upper diameter cutoff. Corollary~\ref{many19} distinguishes continuum many analytical classes with a common halo. Theorem~\ref{finitepositive} gives a nonrecurrent example with upper differentiation error exactly one in the sense of \eqref{error}. Appendix~\ref{dual} gives the finite mixture identity and the local error argument used in these results. For comparison, Appendix~\ref{weighted} constructs examples with arbitrarily slow divergence of $\Phi(t)/t$ once translation invariance is dropped.

\section{Translation invariance without dilation invariance}\label{translation}
In this section every translate is allowed. The shapes will occur at prescribed sizes. The global halo is still defined using all regions. We first give a necessary lower bound, then construct a negative example with $\Phi_\B(t)=o(t\log t)$. The logarithmic lower bound for fully invariant negative bases in \cite{paperone} provides a point of comparison.

We use two elementary facts about weak estimates. For axis-parallel cubes the weak $(1,1)$ constant is at most $3^d$. From a finite active list greedily retain disjoint cubes in decreasing side order. Every omitted cube lies in a concentric triple of a retained cube. On the line one can take the constant two by reducing each finite cover to an irredundant subcover of its union. At a point in three intervals, two of them reaching farthest to the left and right already cover the third, contradicting irredundancy. Also, a weak estimate on the regions of diameter below any fixed $\rho>0$ gives differentiation of $L^1$. For continuous compactly supported $g$, the upper limit of $|\av_R f-f(x)|$ as $R$ shrinks to $x$ is bounded by $M_{\B,(0,\rho)}(f-g)(x)+|f(x)-g(x)|$. Approximate in $L^1$ and use the weak estimate and Chebyshev's inequality.

\subsection{A lower bound from random translations}

\begin{theorem}[The translation alternative]\label{transgap}
Let $\B$ be a translation-invariant Busemann--Feller basis in $\R^d$ with finite halo at every finite argument. Either $M_\B$ has weak type $(1,1)$ or
\[
 \Phi_\B(t)\gtrsim t\,\frac{\log t}{\log\log t}\qquad(t\ge e^e).
\]
The estimate in the second alternative has an absolute implied constant. In particular, if the basis fails to differentiate its native class, this lower bound holds even on every restriction to diameters below a fixed positive number.
\end{theorem}
\begin{proof}
Write $\Phi=\Phi_\B$ and
\[
 c_G(z)=|G\cap(G+z)|,\qquad e(G)=|G|^{-3}\int c_G^2 .
\]
Consider two ways to obtain a list $G_1,\ldots,G_m$ for which
\[
 \max_i\frac1m\sum_{j=1}^m
 \frac{\int c_{G_i}(z)c_{G_j}(z)\,dz}{|G_i|^2 |G_j|}\le\eta
 \tag{T}\label{translist}
\]
at arbitrarily small $\eta>0$. If $\inf e(G)=0$, take a single region. Alternatively suppose that for every $\eps>0$ there are arbitrarily long lists with
\[
 \sup_z|G_i\cap(G_j+z)|\le\eps\min(|G_i|,|G_j|)\qquad(i\ne j).
\]
By Fubini the numerator in \eqref{translist} equals $\int |G_i\cap(G_j+z)|^2\,dz$. Bounding one factor by its supremum gives $\eps+1/m$ in \eqref{translist}, since $e(G_i)\le1$.

\smallskip\noindent\emph{If neither list is available.}
Suppose $e(G)\ge 2c>0$ uniformly, and the lengths of the above lists are bounded by $m_0$ for some fixed $0<\eps<1$. We first verify
\[
 |G+G-G|\lesssim_{\B,c,d}|G|.
\]
Put $S=\{z:c_G(z)>c|G|\}$. Splitting the defining integral at this threshold gives
\[
  2c|G|^3\le \int c_G^2\le c|G|\int c_G+|G|^2|S|.
\]
Since $\int c_G=|G|^2$, we obtain $c|G|\le |S|\le |G|/c$. Since every $G+z$ with $z\in S$ is active for $\ind_G$ at $c$, we have $|G+S|\le\Phi(1/c)|G|$.

Here are the details of the sumset step, using the minimum-growth argument of Petridis \cite[Proposition 2.1]{petridis}. Take the finite index sets $A,B$ of dyadic cubes of side $h$ whose closures are contained in $G,S$, respectively. Both sets being approximated are bounded and open, using translation continuity for $S$. For sufficiently small $h$,
$h^d\#(A+B)\le |G+S|$ and $h^d\#B\ge|S|/2$.
Choose $\varnothing\ne X\subset B$ minimizing $b_0=\#(X+A)/\#X\le 2\Phi(1/c)/c$. Then
\[
 \#(D+X+A)\le b_0\#(D+X)
\]
for every finite $D$. Indeed, insert $u+X$ in order for $u\in D$. If $u+Y$, $Y\subset X$, is its overlap with the preceding union, $u+Y+A$ is already present in the enlarged union. Hence the increase there is at most $\#(X+A)-\#(Y+A)\le b_0(\#X-\#Y)$. Take $D=A$. For each element of $A+A-A$ fix a representation $p-q$ with $p\in A+A$, $q\in A$. The injection $(p-q,x)\mapsto(p+x,q+x)$ gives
$\#(A+A-A)\#X\le\#(A+A+X)\#(A+X)\le b_0^3(\#X)^2$.
The triple sum of the inner approximations to $G$ is covered by $\#(A+A-A)$ cubes of side $3h$. The inner approximations by closed cubes increase to $G$ under dyadic refinement. Since $h^d\#X\le |S|\le |G|/c$, passage to their triple sums gives $|G+G-G|\le 3^d(2\Phi(1/c)/c)^3|G|/c$.

Write $\mathcal H_\alpha(E)=\{M_\B\ind_E>\alpha\}$, and use $\mathcal H^-_\alpha$ for the reflected basis, with the same halo. From a finite active list select by decreasing volume, skipping a region $R$ if it meets a retained $G$ and a translate $K$ of $R$ satisfies $|K\cap G|>\eps|K|$. The retained multiplicity is at most $m_0$, since at a common point all retained regions satisfy the pairwise condition. Every skipped $R$ charged to $G$ lies in
\[
 G+K-K\subset
 \mathcal H^-_\eps\big(\mathcal H_\eps(G+G-G)\big).
\]
Indeed, writing $R=K+z$ and choosing $g_0\in R\cap G$ gives $z\in g_0-K$. For each $h\in G-G$ the translate $K+h$ meets $G+G-G$ on at least $(K\cap G)+h$, proving the inner inclusion. For $a\in K$ and $g\in G$, the region $a+g-K$ meets that halo on $a+g-(K\cap G)$. Its relative intersection exceeds $\eps$. The union charged to $G$ therefore has measure at most $\Phi(1/\eps)^2|G+G-G|$ by reflection and two applications of the halo estimate, independently of the skipped list. Summing over the retained regions for an input $|f|$ at height $\lambda$ gives the bound $C m_0\|f\|_1/\lambda$. Finite exhaustion proves weak type $(1,1)$.

\smallskip\noindent\emph{The consequence of \eqref{translist}.}
Let $a_k=\Prob\{\operatorname{Poisson}(1)\ge k\}$. For fixed $k\ge2$ choose $\eta\le a_{k-1}^2/16$ and a list satisfying \eqref{translist}. Put all shapes in $[-D,D]^d$. In $[-L-D,L+D]^d$ take independent Poisson processes of translation vectors, with intensity $1/(m|G_i|)$ for type $i$. Equivalently the count of each type is Poisson with mean its intensity times the box volume, and given the count its vectors are independent uniform points. In $Q=[-L,L]^d$ the covering count $N(x)$ has the Poisson law of mean one. Put $E=Q\cap\{N\ge k\}$. Then $\E|E|=a_k|Q|$.

Insert a specified additional copy $u+G_i$, $u\in Q'=[-L+D,L-D]^d$. Recompute $E$ with count $N+\ind_{u+G_i}$. The inserted copy's average of $\ind_E$ has mean $a_{k-1}$. For two points of this copy the remaining counts are sums of their common Poisson count and two independent residual counts, all three independent by splitting the center sets. For a partition into sets of probabilities $p_l$, the joint generating function of the counts from a Poisson total of mean $\lambda$ is $\exp(\lambda(\sum_l p_l z_l-1))=\prod_l\exp(\lambda p_l(z_l-1))$, which proves this splitting rule. Conditional on the common count, the threshold events are independent. The residual counts have the same mean because both total counts have mean one. Thus, writing $C$ for the common count and $p(C)$ for the conditional probability of either event, their covariance is $\Var(p(C))\le\E(p(C)-p(0))^2\le\Prob(C>0)$. This probability is bounded by the mean
\[
 m^{-1}\sum_j c_{G_j}(x-y)/|G_j|.
\]
Averaging over two uniform points of the inserted copy gives variance at most $\eta$ by \eqref{translist}. Chebyshev gives activity above $a_{k-1}/2$ with probability at least $3/4$.

The expected sum of volumes of actual active copies with centers in $Q'$ is therefore at least $3|Q'|/4$. Indeed, for each type one may remove a distinguished point in the sum over centers and integrate it back against the intensity, by $r\Prob(Z=r)=(\E Z)\Prob(Z=r-1)$ for a Poisson count $Z$. This applies to the test recomputed with the distinguished point inserted. Let $V$ be the union of these active copies. This is a random finite union inside $Q$, and $|V|\le\Phi(2/a_{k-1})|E|$ whenever $|E|>0$. If $|E|=0$ then $V=\varnothing$. Cauchy--Schwarz on the product of space and probability gives
\[
 \frac34|Q'|\le \E\int_Q\ind_V N
 \le (\E|V|)^{1/2}\left(\int_Q\E N^2\right)^{1/2}.
\]
Since $\E N^2=2$ on $Q$, we obtain
\[
 \Phi(2/a_{k-1})a_k |Q|\ge 9|Q'|^2/(32|Q|).
\]
Let $L\to\infty$. Now $ka_k\le a_{k-1}$ by the Poisson identity, so for $t_k=2/a_{k-1}$ we have $\Phi(t_k)/t_k\ge9k/64$. Also $t_{k+1}=2/a_k\le2e\, k!$. For $1<s<t$, retain a fraction $s/t$ of the input on each atom of a finite list active at $1/s$. Nonatomicity allows this choice and the list stays active at $1/t$. Finite exhaustion gives $\Phi(t)/t\ge\Phi(s)/s$. Since $\log t/\log\log t\lesssim k$ on $[t_k,t_{k+1}]\cap[e^e,\infty)$ this proves the bound. Corollary~\ref{both17} refines the leading coefficient. If any small-diameter restriction had weak type $(1,1)$, continuous approximation would give differentiation of $L^1$. This proves the last assertion.
\end{proof}

\subsection{A regular order below the logarithmic boundary}

For $x\ge1$ put
\[
 D(x)=\sqrt{\log\log(e^e+x)},\qquad
 \sigma(x)=1+\log D(x),\qquad F(x)=x/\sigma(x),\qquad
 A(t)=t\frac{1+\log^+t}{\sqrt{\sigma(1+\log^+t)}}
\]
with $A(0)=0$. The functions $F$ and $\sigma$ increase, as follows by differentiation. In particular $F(2x)\le 2F(x)$, $F(x)=o(x)$ and $F(x)\to\infty$. The function $A$ is regularly varying of index one, meaning $A(ct)/A(t)\to c$ for every fixed $c>0$.

\begin{theorem}[A translation-invariant negative example]\label{transbad}
In every finite dimension there exists a translation-invariant Busemann--Feller density basis of finite unions of open boxes with
\[
 \Phi_\B(t)\sim A(t)\quad(t\to\infty),\qquad
 \Phi_\B(t)/t\to\infty,\qquad \Phi_\B(t)=o(t\log t).
\]
A nonnegative compactly supported $f$ has $\int A(f)<\infty$ and infinite upper derivative at every point of the unit cube. The family is not closed under all positive dilations.
\end{theorem}

The ranks $d_{ij}$ below form a permutation of $1,\ldots,N$ along every row and down every column. The column property controls the cost of deleting small ranks. The row property gives the harmonic sum in the divergent example. Only two grids per stage are needed because translations at one fixed size preserve the mesh. We give the probabilistic estimates including the passage to arbitrary real translations.

\begin{proof}
\emph{One stage on the line.}
Let $N$ run over all sufficiently large powers of two. For a fixed $N$ set
\[
 x_j=N^{8j},\quad d_{ij}=1+((i-j)\bmod N),\quad
 a_{ij}=\frac{N x_j}{d_{ij}D(x_j)},\quad
 B=x_N^2,\quad 1\le i,j\le N.
\]
Use open cells of a coarse grid of length $\rho=1/m$ in $(0,1)$, and fine cells of length $\delta=1/(ml)$. On the coarse cells take independent bits $P_i,Y_j$ with respective means $1/N,e^{-x_j}$. On each fine cell choose independent uniforms $V_i$ on $[0,1]$, independent of the first grid. Write $X_i(a)=\{V_i<a/B\}$, with $0\le a\le B$, using only cell interiors and extending all indicators by zero. Take
\[
 G_i=(P_i\cap X_i(N))\ \cup\
       \bigcup_{j=1}^N(Y_j\cap X_i(a_{ij})).
\]
Here and below an indicator and its set of ones are identified when convenient.

Choose the two grids in succession so that
\[
 |P_i|\asymp N^{-1},\quad |\textstyle\bigcup_i P_i|\ge1/3,\quad
 |Y_j|\asymp e^{-x_j},\qquad
 |P_i\cap X_i(N)|\asymp B^{-1},\quad
 |Y_j\cap X_i(a_{ij})|\asymp |Y_j|a_{ij}/B .
\]
Require also that every coarse cell contain a winning fine cell for each $X_i(N)$. The bounds follow by taking frequencies within a factor of two of their means on the unit interval for the coarse variables and in every coarse cell for the fine thresholds. For the coarse union use $1-(1-1/N)^N>1/2$ and accuracy $1/6$. Thus $|G_i|\asymp1/B$ and $G_i$ lies in a union of coarse cells of total length $O(1/N)$.

\smallskip\noindent\emph{Simultaneous product estimates.}
In addition impose the following tests through integer order $B^2$. Take products on $(0,2)$ of at most $B^2$ translated coarse factors and at most $B^2$ translated fine factors. Translate each by an integer multiple of its own mesh in $[0,1]$. For fine thresholds use $N$, the $a_{ij}$ and $\min(B,2p/N^3)$ for $2\le p\le B^2$ integral. We require that every product integral be at most eight times its expectation in this independent model:
\begin{itemize}
\item Attach an independent bit to each distinct coarse mask and integer shift, of its prescribed mean.
\item Attach an independent uniform to each fine row and integer shift. Use the same uniform for every threshold at that pair.
\end{itemize}
The expectation here concerns the product of these formal variables. At any fixed point off the boundaries distinct shifts for a given grid sample different cells. Outside a mask's domain its value is zero, so the ideal expectation bounds the actual pointwise expectation.

The concentration bound used here and below has the following elementary form. Suppose $Z$ depends on finitely many independent variables and changing variable $i$ alone changes $Z$ by at most $c_i$. Reveal the variables successively and take differences of consecutive conditional means. Given the past, each difference has mean zero and lies in an interval of length at most $c_i$. Its conditional log moment generating function at $s$ is bounded by $s^2c_i^2/8$, since the second derivative is a variance under an exponential tilt, at most $c_i^2/4$, and the value and first derivative at zero vanish. Iteration and optimization over $s$ give
\[
 \Prob\{|Z-\E Z|>u\}\le 2\exp\bigl(-2u^2/\textstyle\sum_i c_i^2\bigr)
 \qquad (u>0),
\]
with the deterministic case understood separately.

First impose the coarse-only tests with factor four. For fixed stage all nonzero formal expectations have a positive lower bound independent of the mesh, since only finitely many probabilities and bounded orders occur. Altering one cell variable changes a test integral by at most $B^2/m$. The bounded differences inequality gives failure probability at most $C_N e^{-c_N m}$ per test, against polynomially many choices in $m$. Having fixed a successful coarse grid, the conditional mean of any mixed integral is at most the realized coarse integral times the formal fine expectation. The same argument with $ml$ in place of $m$ gives the factor eight for all mixed tests by taking $l$ large. The frequency conditions can be met simultaneously. In particular, raising any nonnegative weighted sum of such products, each with at most one factor of each grid, to an integer power $p\le B^2$ gives the same comparison by expansion.

\smallskip\noindent\emph{Weights and shifts.}
Consider a finite list of translates $u+G_i$ with $0\le u<1$, active on $E$ at $1/t$. Put $U$ equal to their union and $W=|U|\le 2$. Assume $W>0$. Assign each point of $U$ to its first covering translate, and use the assigned lengths as weights. Thus all weights sum to $W$. Group by row $i$ and fine shift $q=\lfloor u/\delta\rfloor$, with summed weight $w_{iq}$. Put $g=\lfloor q/l\rfloor=\lfloor u/\rho\rfloor$. For an absolute $C_0$,
\[
 w_{iq}\le C_0/B,\qquad \sum_{q:\lfloor q/l\rfloor=g}w_{iq}\le C_0/N .
\]
Indeed, sweeping any union of grid cells through one mesh at most doubles its length. Use the fine support for the first bound and its coarse cover for the second.

For $p=\max(2,\lceil\log t\rceil)$ we have $F(p)\asymp F(1+\log t)$. If $B\le F(p)$, activity and $|G_i|\gtrsim 1/B$ already give $W\lesssim t F(p)|E\cap U|$. Otherwise $p\le B^2$ for large $B$ since $F(x)\ge\sqrt x$ for large $x$. Columns with $x_j>2p$ contribute, on each translate, at most
\[
 B\sum_{x_j>2p}|Y_j\cap X_i(a_{ij})|
 \lesssim\sum_{x_j>2p}x_j^{9/8}e^{-x_j}<c_0/(2t),
\]
taking $N$ sufficiently large, where $B|G_i|\ge c_0>0$. Indeed $1/t\ge e^{-p}$ and the sum after multiplication by $e^p$ is bounded by the tail of a convergent series starting at $N^8$.

If there are no remaining columns use only the private term $Z_1$ below. Otherwise, if the largest remaining $x_j$ exceeds $p/N^4$, call this column exceptional. In every other remaining column $a_{ij}\le 2p/N^3$, by $x_{j+1}=N^8x_j$. All these other pieces together lie in $X_i(a_0)$ with $a_0=\min(B,2p/N^3)$, by using the same fine uniform in a row. For the exceptional column only, put $m_g=\sum_{i,q:\lfloor q/l\rfloor=g}w_{iq}$. In group $g$ discard the rows with $d_{ij}<c N m_g$. Since the ranks are distinct, their weight is at most $C_0 c m_g$. Take $0<c\le1/(2C_0)$, so that summing over $g$ leaves at least half the original weight. Keeping $W=|U|$ unchanged and using the same letters for the remaining weights gives
\[
 \sum_{i,q:\lfloor q/l\rfloor=g} w_{iq}a_{ij}
 \le x_j/(c D(x_j)).
\]
If there is no exception no deletion is needed. This selection is common to all terms in the estimate at the present threshold.

Replace each translated fine test by the sum of its shifts $q\delta,(q+1)\delta$, and each coarse test by the sum at $g\rho,(g+1)\rho$. These are majorants almost everywhere, since the two adjacent shifts cover the swept cells. Each fixed choice of offsets preserves equality and inequality of the shift indices on each grid. Several fine shifts can share the same coarse bit. In particular all rows in a given coarse group use the same $Y_{jg}$. For each fixed choice of offsets, the resulting sums, multiplied by $B$ and weighted as above, have their $p$th integrals bounded by eight times the corresponding formal $p$th moments. Different choices of offsets are combined by the triangle inequality. Suppressing the fixed offsets, the three formal sums are
\[
 Z_1=\sum_{i,q} B w_{iq}P_{ig} X_{iq}(N),\qquad
 Z_2=\sum_{i,q} B w_{iq} X_{iq}(a_0),\qquad
 Z_3=\sum_{i,q} B w_{iq}Y_{jg} X_{iq}(a_{ij}).
\]
Set $Z_3=0$ if there is no exception and $Z_2=0$ if there are no nonexceptional remaining columns. In this display $X_{iq}(a)$ is a bit with mean $a/B$, and the coarse variables are as in the formal product tests.

\smallskip\noindent\emph{Exponential moments.}
Take $\theta=c_1\sigma(p)$ with $0<c_1 C_0\le1/2$. For $0\le u\le C_0$ write $e^{\theta u}-1\le K u$ where $K=C e^{C_0\theta}\le C D(p)^{1/2}$, increasing $C$ if needed. Conditional on the coarse bits, a group of distinct fine pairs present in a given sum contributes to the exponential moment at most
$\exp(K\sum w_{iq}a)$, with the appropriate thresholds $a$. This follows by multiplying the Bernoulli expectations and using $1+z\le e^z$.

For $Z_1$ take one group per $(i,g)$ and let $s_{ig}=\sum_{q:\lfloor q/l\rfloor=g}w_{iq}$. By independence and $Ns_{ig}\le C_0$,
\[
 \log\E e^{\theta Z_1}\le N^{-1}\sum_{i,g}(e^{KNs_{ig}}-1)
 \le W K e^{C_0K}\le C Wp.
\]
Here $K\le C(\log\log(e^e+p))^{1/4}$, so $\log K+C_0K=o(\log p)$ as $p\to\infty$. For $Z_2$ we have $\log\E e^{\theta Z_2}\le W K a_0\le C Wp$, since $p\le N^{32N}$ gives $D(p)\lesssim\sqrt{\log N}$.

When there is an exceptional column, for $Z_3$ put $x=x_j$ and $b_g=\sum_{i,q:\lfloor q/l\rfloor=g}w_{iq}a_{ij}$. We have $x/2\le p<N^4 x\le x^{3/2}$, hence $D(p)\lesssim D(x)$. Thus $K b_g\le C x/\sqrt{D(x)}\le x/2$ for all large $N$. Independence of the $Y_{jg}$ gives
\[
 \log\E e^{\theta Z_3}
 \le e^{-x}\sum_g(e^{K b_g}-1)
 \le e^{-x/2}K\sum_g b_g\le C W ,
\]
using $\sum_g b_g\le W N x$. The very small coarse probability is used before summing the groups.

For each nonzero sum, $\E(e^{\theta Z}-1)\le C Wp\,e^{C Wp}\le W e^{C'p}$ since $W\le2$. Extract the $p$th term of the exponential series. After the product comparison and the triangle inequality over the bounded number of offsets, the resulting spatial majorant $Z^*$ satisfies
\[
 \|Z^*\|_p\le C(p/\theta)W^{1/p}\lesssim F(p) W^{1/p}.
\]
On each retained translate use its original assigned weight. Activity, after deleting the negligible columns, and H\"older give
\[
 c_0 W/(4t)\le\int_{E\cap U} Z^*
 \lesssim F(p) W^{1/p}|E\cap U|^{1-1/p}.
\]
The factor $(t F(p))^{1/(p-1)}$ is bounded. We conclude $W\lesssim t F(1+\log t)|E\cap U|$ in each unit block. The same argument works for $0\le f\le1$ with $\int_U f$ on the right, since powers of $f$ of order at least one are bounded by $f$.

\smallskip\noindent\emph{From line stages to boxes.}
Fix the dimension $d$. At a main stage use the shapes $G_i\times(0,1)^{d-1}$. Restrict the input first to the union of the finite active list, which preserves every tested integral. Group the translation vectors into unit lattice blocks. In a block the transverse intervals lie in a common cube of side two. Integrate the input over this transverse cube and divide by $2^{d-1}$. This gives a function between zero and one that activates every projected translate at $1/(2^{d-1}t)$. The union volume in the block is at most $2^{d-1}$ times its projected length. The one-dimensional estimate, with the input confined to the enclosing block of side two, and bounded overlap of these blocks give a single-stage bound $C_d tF(1+\log t)|E|$. This estimate holds also with the input restricted to the union of the active regions in the list. The transverse factor is omitted if $d=1$.

\smallskip\noindent\emph{Auxiliary stages fixing the leading constant.}
Write $F_*(x)=x/\sqrt{\sigma(x)}$, so $F=o(F_*)$. For every sufficiently large integer $j$ take a separate stage with
\[
 B_j=2^{-d}F_*(j),\qquad \eps_j=(e^{-j}/B_j)^{1/d}.
\]
In the unit cube use the prototype $H_j$ consisting of a private set $X\times(0,1)^{d-1}$ and all $2^d$ open corner cubes of side $\eps_j$. Here $X$ is a single fine mask on $(0,1)$ with probability $1/B_j$. Require the fine product tests for threshold one through order $\lceil B_j^2\rceil$, $|X|=(1+o(1))/B_j$, and a winning open cell within $\eps_j/10$ of every point of $(0,1)$. These follow by the preceding construction on a sufficiently fine mesh $\delta_j<\eps_j/10$, using a refinement of a preliminary equal partition of mesh below $\eps_j/10$ and requiring a winner in each preliminary cell. Thus $|H_j|=(1+o(1))/B_j$.

At this single stage, for the union $U$ of any active list, Fubini gives the exact upper estimate
\[
 |U|\le 2^d t |H_j|^{-1}|E\cap U| .
\]
Indeed at every point of $U$ a cube of side two centered there contains one active translate. If $j>\log t+C_d'$ for a sufficiently large fixed $C_d'$, the added cubes contribute less than $1/(2t)$ to the average. In that case we have the stronger bound
\[
 |U|\lesssim_d tF(1+\log t)|E\cap U|.
\]
To see this, work in a unit translation block as above, using the projection of the whole output. It is a union of translates of $X\cup (0,\eps_j)\cup(1-\eps_j,1)$. Its assigned weights in a fine bin still total $O(1/B_j)$ since the two intervals sweep length at most $2(\eps_j+\delta_j)$. Only the private factor is needed in the input estimate, with threshold decreased by a fixed dimensional factor. For $p=\max(2,\lceil\log t\rceil)$ we have $p\le\lceil B_j^2\rceil$ for large $j$. Apply the preceding $Z_2$ calculation with threshold one, for which $\log\E e^{\theta Z_2}\le W K\le C Wp$. The two offsets, H\"older and transverse integration give the asserted bound.

\smallskip\noindent\emph{Combining prescribed sizes.}
Interlace the main and auxiliary stages in their respective orders. At stage $s$ use every translate of each prototype multiplied by one number $\lambda_s>0$. Let $\delta_s'$ denote the shortest side in its finite box description. Choose $\lambda_1\le1$ and
$\lambda_{s+1}<2^{-s}\lambda_s\delta_s'$. Include all ordinary axis-parallel cubes. For a finite active list of the stage regions, process stages in increasing order. Retain every region disjoint from all previously retained stages. Impose no disjointness within the current stage. Write $U_s$ for its retained union. Every omitted region lies in a maximum-norm neighborhood of an earlier $U_s$ of radius $\lambda_{s+1}$. The measure of this neighborhood is at most
\[
 (1+2\lambda_{s+1}/(\lambda_s\delta_s'))^d |U_s|.
\]
Indeed along one axis each nonempty component of each fiber has length at least $\lambda_s\delta_s'$. Enlarge along one axis at a time, preserving the same lower bound on the original box side lengths.

The retained $U_s$ are mutually disjoint. Each single-stage estimate scales with input $|E\cap U_s|$. The main stages and the auxiliary stages with $j>\log t+C_d'$ therefore cost $o(tF_*(1+\log t))|E|$ altogether. For the remaining stages the supremum of the Fubini coefficients, including the enlargement factors, is at most $(1+o(1))tF_*(1+\log t)$. Indeed the factors tend to one, $2^d/|H_j|\sim F_*(j)$ and $F_*(x+C)/F_*(x)\to1$ for fixed $C$. Any fixed finite prefix costs $O(t)|E|$. Adding the cube bound and taking finite exhaustion proves the upper limit and density.

For the reverse inequality fix $0<\eta<1$ and take $j=\lfloor\log t-C\rfloor$ with $C$ large depending on $d$. In normalized coordinates test on a cube centered at zero of volume $(1+\eta)|H_j|/t$. Its side $w$ is below $\eps_j/2$ for all large $t$. In each orthant choose the corresponding corner of $H_j$ to contain the test cube. More explicitly, on a positive axis choose the left end of the translated unit interval in $[w/2-\eps_j,-w/2]$. On a negative axis choose the right end in $[w/2,\eps_j-w/2]$. Every such translate is active. Each point in the orthant whose absolute coordinates lie between $\eps_j$ and $1-\eps_j$ can be placed in the private part of one such translate. Indeed the first-coordinate freedom has length $\eps_j-w>\eps_j/2$ and its interval of inverse coordinates lies inside $(0,1)$ and meets $X$. The other coordinates already lie in their translated unit intervals. The output volume is at least $2^d(1-2\eps_j)^d$. Scaling the test to the prescribed size leaves the ratio unchanged. Since $j=\log t+O(1)$, letting $\eta\downarrow0$ gives the lower limit one.

\smallskip\noindent\emph{A divergent native input.}
For a main stage let $Y_j^+$ be the open $\rho$-neighborhood of $Y_j$, of length at most $3|Y_j|$. Put
\[
 h_j=(N x_j |Y_j|)^{-1},\qquad g_N=\sum_{j=1}^N h_j\ind_{Y_j^+}.
\]
The heights at least double successively and $1+\log^+ h_j\lesssim x_j$. By domination by twice the largest contributing height, $\int A(g_N)\lesssim\sum_j |Y_j| h_j x_j=1$. For $x\in P_i$ choose $z$ in the same coarse cell belonging to $P_i\cap X_i(N)$. The translate $x-z+G_i$ contains $x$ and its $j$th piece lies in $Y_j^+$. Thus
\[
 \av_{x-z+G_i}g_N\gtrsim
 \sum_j h_j a_{ij}|Y_j|
 =\sum_j\frac1{d_{ij}D(x_j)}
 \gtrsim\sqrt{\log N},
\]
because $D(x_N)\lesssim\sqrt{\log N}$.

At its prescribed scale tile a neighborhood of the unit cube by cubes of side $\lambda_s$ meeting $[0,1]^d$. In every tile place a scaled copy of $g_N$ extended constantly in the transverse unit cube, keeping its whole support even where $Y_j^+$ extends past a horizontal endpoint of the tile and taking maxima on overlaps. The total cost is bounded since the number of tiles is $O_d(\lambda_s^{-d})$. On at least a third of each tile the indicated averages hold, with diameters at most $\sqrt d\,\lambda_s$. Translate this entire tiled input by $O_d(q+1)$ vectors, chosen to miss volume below $2^{-q}$ in the unit cube. To see this one can take all tiles meeting $[-1,2]^d$ and sample independent translations uniformly in $[0,\lambda_s]^d$. Each point has success probability at least $1/3$ per trial. Multiply the maximum by $Cq/\sqrt{\log N}\le1$, choosing $N=N(q)$ successively so large that the averages exceed $q$, the diameters are below $1/q$ and the costs $O_d(q(q+1)/\sqrt{\log N})$ are summable. Here $A(\theta t)\le\theta A(t)$ for $0<\theta\le1$.

Take the supremum over $q$ and cover the null set missed infinitely often by open sets $O_q\subset(-1,2)^d$ of cost $|O_q| A(q)<2^{-q}$. Include $q\ind_{O_q}$ in the supremum. Ordinary cubes give divergence on that set. Continuity and monotonicity of $A$ give finite integral, and infinite point values may be redefined on a null set. Since $\Phi_\B(t)\lesssim A(t)$ on the full half-line, this is a native input. Full dilation invariance fails directly. The noncube prototypes occur at only countably many diameters, and such prototypes exist since the corner construction has full coordinate spans and volume tending to zero in normalized coordinates.
\end{proof}

\begin{remark}[The regular logarithmic order under translations]\label{exacttranslation}
The same argument gives $\Phi_\B(t)\sim t(1+\log t)$ with translations alone. Use $F_*(x)=x$ in the auxiliary stages and $A(t)=t(1+\log^+ t)$ for the cost. The main stages still cost $O(t F(1+\log t))=o(A(t))$, and the estimate of $\int A(g_N)$ used only $F_*(x)\le x$. To ensure that the resulting family lacks full dilation invariance, observe that its noncube regions have only countably many diameters. For comparison, the fully invariant construction in \cite{paperone} gives two-sided comparison at the logarithmic boundary. The argument there for prescribing asymptotic equivalents uses strict superlogarithmic growth.
\end{remark}

\section{Finite positive error without recurrence}\label{finiteerror}
The translation estimates also decide whether the exact error in \eqref{error} can be strictly between zero and infinity. Here the strict threshold in the definition of the halo is important.

\begin{theorem}\label{finitepositive}
On $\R$ there is a translation-invariant density basis of finite unions of open intervals with $L_\B=1$. Its halo is nondoubling and satisfies $\Phi_\B(t)=o(t\log t)$. In the same setting the lower order in Theorem~\ref{transgap} is attained by a positive basis.
\end{theorem}
\begin{proof}
Write $\ell(t)=(1+\log^+t)/\log(e+\log^+t)$, with $\ell(0)=1$. This increasing function satisfies $\ell(t^2)\lesssim\ell(t)$. Take integers $B_j$ tending to infinity with $B_{j+1}>B_j^2$, and put
\[
 X_j=B_j\sqrt{\log B_j},\quad
 \eps_j=e^{-X_j}/B_j,\quad I_j=(0,\eps_j),\quad G_j=P_j\cup I_j.
\]
Use the single fine masks of Section~\ref{translation} with probability $1/B_j$, product tests through order $B_j^2$, mesh $\delta_j<\eps_j/10$, $|P_j|\sim1/B_j$ and a winner within $\eps_j/10$ of every point of $(0,1)$. Take all translates of $\lambda_j G_j$ and all ordinary intervals, with $\lambda_{j+1}<2^{-j}\delta_j\lambda_j$ and $\lambda_1=1$. We also consider the separate basis with $I_j$ omitted. Since $B_j|G_j|\to1$, put $T_j=|G_j|/\eps_j\sim e^{X_j}$, taking the initial $B_1$ large and the sizes accurate enough that $T_j$ increase.

\smallskip\noindent\emph{The private estimate.}
For either choice, at one normalized stage in a unit translation block let $U$ be the union of a finite list and $W=|U|$. Assign weights as in Section~\ref{translation} on the whole regions, and set
$Z=\sum_u w_u B_j\ind_{u+P_j}$.
We have $\|Z\|_1\lesssim W$ and for every integer $p\ge2$,
\[
 \|Z\|_p\lesssim \frac{p}{\log(e+p)} W^{1/p}.
\]
Indeed for $p\le B_j^2$ use the fine-only calculation for $Z_2$ with threshold one, taking $\theta=c\log(e+p)$ small enough that $K\lesssim p$. The weight in each bin is $O(1/B_j)$ including the interval $I_j$. For larger $p$, use $Z\le2B_j$ and the integral bound. Writing $Z^*$ for the nonincreasing rearrangement with respect to Lebesgue measure, we obtain $Z^*(Ws)\lesssim \ell(1/s)$ for $s>0$. Take $p=\max(2,\lceil\log(1/s)\rceil)$ for $s\le1$ and use the first moment otherwise.

This gives two estimates for the union of the whole regions. First, the condition $B_j\int_{u+P_j}\ind_E>1/t$ costs $O(t\ell(t)|E|)$ by H\"older as before. Second, for every $\eta>0$ the condition $B_j\int_{u+P_j}h>\eta$ for $h\ge0$ costs $C_\eta\int h\ell(h)$. Indeed for a list satisfying it,
\[
 \eta<W^{-1}\int h Z\lesssim\int_0^\infty h^*(Ws)\ell(1/s)\,ds .
\]
Here the rearrangement bound follows by layer cake, bounding the intersection of any two superlevel sets by the smaller of their measures. On $0<s<\alpha$ where $h^*(Ws)\le s^{-1/2}$ the integral is at most $\int_0^\alpha s^{-1/2}(1+|\log s|)\,ds$, which tends to zero. Elsewhere $\ell(1/s)\lesssim_\alpha\ell(h^*(Ws))$ by the bound on $\ell(t^2)$ when $s<\alpha$, and by $\ell\ge1$ when $s\ge\alpha$. Choose $\alpha$ small enough to absorb the first part. Equimeasurability bounds the rest by $C_\alpha W^{-1}\int h\ell(h)$, proving the claim. In both estimates restrict the input to $U$ first. Summing unit blocks and assembling scales by the disjoint-stage argument of Section~\ref{translation} proves both estimates globally, with normalized integrals after rescaling.

\smallskip\noindent\emph{The lower order and the jump in cost.}
For either shape $R=P_j$ or $G_j$, $e(R)\to0$ in the notation of Theorem~\ref{transgap}. Indeed for $|z|\ge\delta_j$ the private autocorrelation is $O(B_j^{-2})$ by the two-factor test on distinct lattice shifts and linear interpolation between successive grid shifts. The extra interval costs at most $2\eps_j$. On $|z|<\delta_j$ use $c_R\le |R|$, and on the remaining range use $\int_{|z|\ge\delta_j} c_R\le |R|^2$. Thus $e(R)\lesssim B_j\delta_j+1/B_j+B_j\eps_j$. The quantity $e(R)$ is unchanged by dilation, since $c_{\lambda R}(z)=\lambda^d c_R(z/\lambda)$. The single-region Poisson test, which does not require prior finiteness, gives $\Phi(t)\gtrsim t\ell(t)$ for both bases. For the private basis the two preceding estimates now give the matching upper bound and positivity by bounded truncation.

For the basis with $I_j$, the input $(-\eps_j,2\eps_j)$ activates translates covering $(0,1)$ at every $t>T_j$. The chosen shifts can be taken smaller than $\eps_j/10$ in absolute value. At any $T_j<v<t$ this test gives $\Phi(v)\ge1/(3\eps_j)$ after rescaling to the prescribed size. Thinning on the atoms of a finite active list and exhausting the output give
$\Phi(t)/t\ge\Phi(v)/v\ge 1/(3v\eps_j)$. Sending $v\downarrow T_j$ and using $\eps_j T_j=|G_j|$ gives
\[
 \Phi(t)\gtrsim B_j t\qquad(t>T_j).
\]
For any $0<\eta<1$, stages with $t\le(1-\eta)T_j$ require private contribution above $\eta/t$, hence $B_j\int_{u+P_j}\ind_E> B_j|G_j|\eta/t\gtrsim\eta/t$ in normalized coordinates. For the others compare with the enclosing interval, obtaining
\[
 \Phi(t)\lesssim_\eta t\big(\ell(t)+\max_{T_j<t/(1-\eta)} B_j\big)
\]
with empty maximum zero. This proves finiteness, density and $\Phi(t)=o(t\log t)$ since $B_j=o(X_j)$. In particular at $t=(1-\eta)T_j$, $\Phi(t)/t=o(B_j)$ because $B_{j-1}=o(B_j)$ and $\ell(T_j)=o(B_j)$. Taking $\eta=1/4$ gives $\Phi(3T_j/2)/\Phi(3T_j/4)\to\infty$, verifying nondoubling directly. The lower estimate is used only strictly above $T_j$.

\smallskip\noindent\emph{The exact error.}
In normalized coordinates the input $(1-\eta)T_j\ind_{(-\eps_j,2\eps_j)}$ has native integral $o(1)$, and its averages are at least $1-\eta$ on a list covering length at least $1/2$, by finite exhaustion. Rescale to $\lambda_j$ and restrict to the union. The cost normalized by its volume is at most $6\eps_j\Phi((1-\eta)T_j)=o(1)$, since $\eps_j T_j=|G_j|\sim1/B_j$. Every listed diameter is at most $\lambda_j\to0$. For every fixed $a,\rho>0$, Lemma~\ref{finite} gives $\en(a,\rho)\ge1-\eta$ on passing to the limit. Hence $L_\B\ge1$.

Conversely, for $h\ge0$ split the average over each $G_j$ into the contribution from $P_j$ and that from $I_j\setminus P_j$. On the latter the part of $h$ at most $T_j$ contributes at most one. For $h>T_j$ we have $B_j h\lesssim\Phi(h)$, so the remaining contribution is bounded by a constant times the enclosing interval average of $\Phi(h)$. This is unchanged under rescaling. Thus for every $\eta>0$,
\[
 |\{M_\B h>1+\eta\}|\lesssim_\eta\int\Phi(h)
\]
by the private estimate and the interval maximal inequality. Apply this to $h=f\ind_{\{f>M\}}$ for a nonnegative native input, then let $M\to\infty$. The bounded truncations differentiate and the upper error is at most one almost everywhere. Theorem~\ref{gap} gives $L_\B=1$ and forces nondoubling. Finally $\diam G_j\to1$ by the net condition, so $|G_j|/\diam G_j\to0$. A fixed sufficiently late shape has a positive ratio below one, shared by only finitely many stages and by no interval. Homotheties preserve this ratio, so even this singleton cannot recur at arbitrarily small scales.
\end{proof}

\section{A negative basis at the translation endpoint}\label{sharptranslation}

The order attained by the positive example in Theorem~\ref{finitepositive} also permits divergence. We use the same function
\[
 \ell(t)=\frac{1+\log^+t}{\log(e+\log^+t)}\quad(t>0),\qquad \ell(0)=1 .
\]
In fact the halo itself can be made regularly varying.

\begin{theorem}[Sharp negative translation endpoint]\label{negativeendpoint}
For each $d\ge1$ there is a finite $K_d$ such that for every $K>K_d$ there exists a translation-invariant Busemann--Feller density basis $\B$ of finite unions of open boxes in $\R^d$ satisfying
\[
 \Phi_\B(t)\sim Kt\ell(t)\sim K\,\frac{t\log t}{\log\log t}
 \qquad(t\to\infty).
\]
There is a nonnegative compactly supported $f$ such that
\[
 \int_{\R^d} f\ell(f)<\infty,\qquad
 \oD_\B f(x)=\infty\quad(x\in[0,1]^d).
\]
In particular $\B$ is negative. The order is minimal by Theorem~\ref{transgap}.
\end{theorem}

The main construction alone gives two-sided comparison. To set the leading constant we will add the corner cubes of Theorem~\ref{transbad} at separate sizes. The key point in the main construction is that a rare event can carry many labels from one path. The fraction of labels participating in a column decreases geometrically with depth. This makes it inexpensive to discard labels below an already crowded part of a path. We need one such selection to work for many columns at once.

\subsection{Partitions and a simultaneous selection}

For a sufficiently large integer $D$ set $J=2^D$. There are $J$ columns. Write
\[
 X_j=J^{32(J+j)},\qquad
 W_j=2^{\lfloor\log_2(X_j/\log X_j)\rfloor}\quad(1\le j\le J),
 \qquad M=W_J .
\]
At level $1\le i\le D$ use $M_i=4^iM$ labels $(i,r)$, $1\le r\le M_i$, each of weight $b_i=1/(D M_i)$. Thus their total weight over all levels is one. Put $B=D M_D$. We will use
\[
 W_{j-1}\le4J^{-32}W_j\ (j\ge2),\qquad
 \log(e+B^2)\le6\log X_1,\qquad
 DJ\log(M_D+1)=o(W_1).
\]
These follow from $X_J<X_1^2$ and $4^D=J^2$.

In column $j$ take as participants at level $i$ the indices
\[
 P_{ij}=\{1\le r\le M_i:r\equiv j\pmod {2^i}\}.
\]
Each label participates in exactly $J/2^i$ columns. Partition $P_{ij}$ into $n_{ij}=2^i M/W_j$ numbered blocks of $W_j$ labels each. This is integral since the $W_j$ are powers of two. In each column form a binary forest by giving block $v$ the children $2v-1,2v$ at the next level. A uniformly chosen leaf visits a uniformly distributed block at every level.

\begin{lemma}[Sparse selections]\label{partition17}
The partitions can be chosen so that for each $i$ and every set $A$ of $s\le M_i/J^8$ indices at that level,
\[
 \sum_{j=1}^J\ \sum_{\substack{V\text{ a block of }P_{ij}\\
                 |V\cap A|\ge W_j/D}} |V\cap A|\le 8s .
\]
Here vertical bars on finite sets denote cardinality.
\end{lemma}
\begin{proof}
For each pair $(i,j)$ independently permute its participants into the numbered slots uniformly. Fix $i$, put $m=M_i$ and take $s>0$. Call a block in the inner sum heavy. There are at most $\lfloor Ds/W_j\rfloor$ such blocks in column $j$. By listing their numbers with dummy entries, the total number of choices of candidate blocks is at most
\[
 \prod_j(m+1)^{\lfloor Ds/W_j\rfloor}
 \le\exp\big(DsJ\log(m+1)/W_1\big)\le e^s .
\]
If there are at least $8s$ incidences, specify $8s$ distinct pairs $(j,r)$ with $r\in A$, in at most $(eJ/8)^{8s}$ ways. For prescribed blocks and pairs, the probability of all these incidences is at most $(DJs/m)^{8s}$. Indeed in column $j$ at most $Ds$ of the $m/2^i$ slots are specified. For $k$ prescribed participants and $v$ specified slots, the probability is $\binom vk/\binom{m/2^i}k\le(v/(m/2^i))^k$, interpreted as zero for $v<k$. We count fixed candidate blocks before testing the incidences, without conditioning on their being heavy. A nonparticipant gives probability zero. Multiply over columns and include the at most $(em/s)^s$ choices of $A$. The failure probability for this $i,s$ is at most
\[
 \big[e^2(eDJ^2/8)^8(s/m)^7\big]^s\le (C J^{-32})^s .
\]
Here $D\le J$ and $(s/m)^7\le J^{-56}$. Summing gives at most $DCJ^{-32}/(1-CJ^{-32})<1$ for large $D$. Fix successful partitions.
\end{proof}

\begin{lemma}[Selection along paths]\label{prune17}
Let $A_i$ be arbitrary sets of indices at the respective levels, of total weight $w=\sum_i b_i|A_i|$. For any one designated column we can keep weight at least $31w/32$ so that every path in the column carries at most $34W_j$ kept labels. If $|A_i|\le M_i/J^8$ for every $i$, a single selection of weight at least $3w/4$ has this property in every column.
\end{lemma}
\begin{proof}
In a tested column $j$ let $q_i=|A_i\cap V_i|/W_j$ on a path visiting blocks $V_i$. Delete the selected labels of a block if $\sum_{h<i}q_h\ge33$. The decision depends only on its strict ancestors. Use the original $A_i$ for all decisions, taking the union of deletions over tested columns. Up to and including the first crossing the sum is at most $34$. This proves the path bound, also if no crossing occurs.

Write $\E_j$ for expectation over a uniform leaf. Then
\[
 (D2^i)^{-1}\E_j q_i=b_i|A_i\cap P_{ij}|
\]
since $\E_j q_i=|A_i\cap P_{ij}|/(n_{ij}W_j)$. The identity also holds on restricting the sum to any subcollection of blocks, with the expectation of $q_i$ times its indicator on the left. The strict ancestors with $q_h<1/D$ contribute less than one in total. On deletion those with $q_h\ge1/D$ therefore contribute at least $32$. The weight deleted by this column is at most
\[
 \frac1D\E_j\sum_i 2^{-i}q_i\ind_{\{\sum_{h<i}q_h\ge33\}}
 \le\frac1{32D}\E_j\sum_h2^{-h}q_h\ind_{\{q_h\ge1/D\}},
\]
using $q_i\le1$ and $\sum_{i>h}2^{-i}\le2^{-h}$. The last expression is one thirty-second of the weight of the selected incidences in heavy blocks. This costs at most $w/32$ for one column and at most $8w/32$ over all columns under the size hypothesis, by Lemma~\ref{partition17}.
\end{proof}

\subsection{Realizing all labels on one grid}

A random symbol is chosen by the following rule.
\begin{itemize}
\item With probability $1-\sum_j e^{-X_j}$ take an ordinary symbol. Choose a level uniformly and then an index uniformly at that level. Output just this label.
\item With probability $e^{-X_j}$ take a symbol of type $j$. Choose a uniform leaf of column $j$ and output all the labels of the blocks on its path.
\end{itemize}
The full symbol records the single label or the pair consisting of column and leaf. A participating label at level $i$ is present conditionally on type $j$ with probability $1/n_{ij}=2^iW_j/M_i$.

Use a grid of $m$ open intervals of length $\delta=1/m$ in $(0,1)$, indexed from zero. Assign independent symbols with this law. Let $G_{ir}$ be the union of cells carrying $(i,r)$ and $E_j$ the union of cells of type $j$. We choose $m$ and the symbols so that each full symbol has frequency between half and twice its probability. In particular,
\[
 |E_j|\asymp e^{-X_j},\qquad |G_{ir}|\asymp b_i,\qquad
 |G_{ir}\cap E_j|\asymp e^{-X_j}\frac{2^i W_j}{M_i}
 \quad(r\in P_{ij}),
\]
with zero intersection for nonparticipants. Indeed $DJ\sum_j W_j e^{-X_j}=o(1)$. The $E_j$ are disjoint, and the $G_{ir}$ together cover every open cell.

We also require a comparison uniform over shifts. For this purpose alone place independent symbols $\xi_v$ of the same law at all sites $-m\le v<2m$, including the original sites. For each list of $k\le 2B$ distinct integers $a_1,\ldots,a_k\in[0,m]$ and every nonnegative function $H$ of $k$ symbols, require
\begin{equation*}\tag{3.a}\label{site17}
 \int_0^2 H\big(\xi_{\lfloor mx\rfloor-a_1},\ldots,
                  \xi_{\lfloor mx\rfloor-a_k}\big)\,dx
 \le4\,\E H(\xi'_1,\ldots,\xi'_k)
\end{equation*}
for independent symbols $\xi'_l$. It suffices to check indicators of individual tuples. Their integrals have mean twice the product probability. Changing one symbol changes an integral by at most $2B/m$. The smallest positive product probability for this fixed $D$ is independent of $m$. Bounded differences on the $3m$ sites therefore give failure probability $O_D(e^{-c_D m})$ per test. There are $O_D((m+1)^{2B})$ tests. The frequency requirements on the original cells hold with probability tending to one as well. This proves simultaneous existence for large $m$. The extra symbols may only increase the counts used below when compared with zero extension of the actual regions. All labels at a common shift read the \emph{same} symbol.

\subsection{The local estimate for arbitrary translations}

\begin{lemma}\label{block17}
Let $U$ be the union of any finite list of $u+G_{ir}$, $0\le u<1$, active at $1/t$ for $0\le f\le1$, $t>1$. Then uniformly in the stage,
\[
                         |U|\lesssim t\ell(t)\int_U f .
\]
\end{lemma}
\begin{proof}
Assume the list nonempty. First replace $f$ by $f\ind_U$ and put $I=\int f$. For each copy use one of the two lattice shifts $\lfloor mu\rfloor/m,(\lfloor mu\rfloor+1)/m$ which gives average greater than $1/(2t)$ on this restricted input. Such a shift exists since both lattice copies have the original measure and together cover the original copy up to endpoints. Keep each resulting pair of shift and label just once. If $W_0$ is the sum of the label weights of these pairs, then $|U|\lesssim\min(1,W_0)$. Indeed $U\subset(0,2)$ and each original copy is within $\delta$ of its chosen lattice copy. Enlarging a union of these grid cells by $\delta$ costs at most a factor three.

If $W_0>1$, stop the list at the first prefix of weight at least one. Otherwise keep the list. Its weight $W$ satisfies $\min(1,W_0)\le W\le2$, so $|U|\lesssim W$. The prefix need not cover $U$. The integral $I$ still refers to the full original union, so all comparisons of averages survive passage to this prefix. There are at most $2B$ pairs because $b_i\ge1/B$.

Write $p=\max(2,\lceil\log t\rceil)$ and $F_p=p/\log(e+p)\asymp\ell(t)$. If $p>B^2$, one active original copy gives $I\gtrsim1/(Bt)$ and $B\lesssim F_p$. Assume henceforth $p\le B^2$. On each rounded copy ignore the cells of types with $X_j>2p$. Their total length relative to $b_i$ is at most
\[
 2DJ\sum_{X_j>2p}W_j e^{-X_j}
 \le e^{-p}\,2DJ\sum_j W_j e^{-X_j/2}=o(e^{-p})
\]
uniformly in $p$ as $D\to\infty$. Since $e^{-p}\le1/t$, the remaining integral on each copy is at least $c b_i/t$.

At integer shift $a$ denote the selected indices by $A_i^a$, their total weight by $w_a=\sum_i b_i|A_i^a|$. Thus $\sum_a w_a=W$. Call a shift sparse if $|A_i^a|\le M_i/J^8$ at every level. There are at most $2DJ^8$ other shifts since each has weight greater than $1/(DJ^8)$. Apply Lemma~\ref{prune17} separately at each shift, testing all columns at sparse shifts and only the last column $j_*$ with $X_{j_*}\le2p$ at the other shifts. If there is no such column keep everything and count only ordinary symbols, with $Z_0=0$ below. At least $3W/4$ survives, and we keep $w_a$ and $W$ at their values before deletion.

Let $Z+Z_0$ count these remaining copies at a point, excluding the ignored cells. Put in $Z_0$ only the contributions of types $j<j_*$ at nonsparse shifts. Each such shift uses at most one type at a point, with at most $D W_j$ labels. Consequently
\[
 \|Z_0\|_\infty\le2D^2 J^8 W_{j_*-1}\lesssim F_p ,
\]
since $W_{j_*}\lesssim F_p$ and successive sizes are separated by a factor at least $J^{32}/4$. Take $Z_0=0$ if fewer than two columns remain.

For $Z$ use the independent model of \eqref{site17}. Let $Z_a$ count at shift $a$ according to the same rules in that model. For $\theta=\log(e+p)/1000$ we have $34\theta W_j\le X_j/2$ by the bound on $\log(e+B^2)$. An ordinary symbol contributes at most one with mean contribution at most $w_a$. Every type counted in $Z_a$ contributes at most $34W_j$ by the path bound. Thus at each nonempty shift
\[
 \E(e^{\theta Z_a}-1)
 \le e^\theta w_a+\sum_j e^{-X_j/2}\le C p w_a,
\]
since $J e^{-X_1/2}=o(1/B)$ and $w_a\ge1/B$. Independence across shifts gives
\[
 \E\big(e^{\theta\sum_a Z_a}-1\big)\le C p W e^{CpW}\le W e^{C'p}.
\]
The number of distinct offsets is at most $2B$. The function in \eqref{site17} may have arbitrarily high powers of the corresponding symbols, since the bound there counts distinct offsets. Apply \eqref{site17} to the nonnegative $p$th power after comparison with the padded array. The exponential series gives $\int_0^2 Z^p\le4p!\,\theta^{-p}W e^{C^\prime p}$, hence
$\|Z\|_{L^p(0,2)}\le C F_p W^{1/p}$. We have kept the factor $W$ by subtracting the constant term before estimating the exponential.

Finally sum the retained lower bounds and apply H\"older to get
\[
 c' W/t\le\int f(Z+Z_0)
       \le C F_p\big(W^{1/p} I^{1-1/p}+I\big).
\]
If $I\ge W$ the result follows directly. Otherwise the first term dominates the second. Since $(tF_p)^{1/(p-1)}$ is bounded, $|U|\lesssim W\lesssim t F_p I$, as required.
\end{proof}

\subsection{Dimensional lifting, divergence and the leading constant}

\begin{proof}[Proof of Theorem~\ref{negativeendpoint}]
At main stage $D$ use all translates of the prototypes
$G_{ir}\times(0,1)^{d-1}$ at a common prescribed size. In normalized coordinates, a finite active list with union $U$ satisfies
\begin{equation*}\tag{3.b}\label{stage17}
                 |U|\le C_d t\ell(t)|E\cap U| .
\end{equation*}
Indeed group translation vectors in unit lattice cubes and restrict the input first to $E\cap U$. In a block all transverse coordinates lie in a common cube of side two. Integrate over it and divide by $2^{d-1}$, obtaining an input between zero and one on the line. Each projected translate is active at $1/(2^{d-1}t)$, and the output volume in the block is at most $2^{d-1}$ times the projected length. Apply Lemma~\ref{block17}, use $\ell(2^{d-1}t)\lesssim_d\ell(t)$ and sum using bounded overlap of the enclosing cubes of side two. This proves \eqref{stage17} and scaling preserves it.

\smallskip\noindent\emph{The input.}
On the line put
\[
 h_D=\sum_{j=1}^J H_j\ind_{E_j},\qquad H_j=\frac{e^{X_j}}{J W_j}.
\]
Since $\ell(H_j)\lesssim W_j$ and the $E_j$ are disjoint, $\int h_D\ell(h_D)\lesssim1$. At every label the average satisfies
\[
 \av_{G_{ir}} h_D
 \gtrsim \sum_{j:\,r\in P_{ij}}
       \frac{H_j e^{-X_j}2^iW_j}{M_i b_i}
 =\frac{J}{2^i}\,\frac{D2^i}{J}=D .
\]
Every open cell carries a label. Thus almost every point of the unit cube has a witnessing region, using the input constant in the transverse coordinates there.

Choose all prescribed sizes to be reciprocals of a sequence of integers tending to infinity. At each main size tile the unit cube by cubes of that side and repeat the normalized input in every tile. The integral cost is unchanged and the witnessing regions are allowed translates. Choose a subsequence $D(q)$ so large that multiplication by $Cq/D(q)\le1$ gives averages above $q$, diameters below $1/q$ and summable costs, using monotonicity of $\ell$. Take the supremum of these inputs. All omitted grid and tile faces together lie in a null set in the unit cube. Cover this set for each $q$ by an open $O_q\subset(-1,2)^d$ with $q\ell(q)|O_q|<2^{-q}$, and include $q\ind_{O_q}$ in the supremum. Ordinary cubes then give infinite upper derivative also on these faces. Continuity and monotonicity of $s\ell(s)$ imply finite integral for the supremum. Redefine infinite values on a null set.

\smallskip\noindent\emph{Combining the sizes.}
Use all ordinary axis-parallel cubes. For the main stages alone, or with the extra stages below interlaced in order, choose the successive sizes so that
$\lambda_{s+1}<2^{-s}\lambda_s\delta_s'$, where $\delta_s'$ is the shortest side in the normalized box description at stage $s$. This is compatible with the tiling requirement. In a finite active list of the prescribed sizes retain every region disjoint from all earlier retained stages. As in Theorem~\ref{transbad}, the retained unions $U_s$ are disjoint, and the entire list has union of volume at most
\[
 \sum_s \alpha_s |U_s|,\qquad
 \alpha_s=(1+2\lambda_{s+1}/(\lambda_s\delta_s'))^d\longrightarrow1.
\]
Thus if $|U_s|\le C_s(t)|E\cap U_s|$, the global coefficient for these stages is at most $\sup_s\alpha_s C_s(t)$. For the main stages alone we obtain finite halo bounded by $O_d(t\ell(t))$, hence density. The input above is native and rules out weak type $(1,1)$ by the usual continuous approximation argument. Theorem~\ref{transgap} gives the matching lower bound.

\smallskip\noindent\emph{Prescribing the constant.}
Fix $K\ge1$. At all sufficiently large integers $j$ use the auxiliary stages of Theorem~\ref{transbad} with
\[
 B_j=\left\lceil 2^{-d}K\ell(e^j)\right\rceil,\qquad
 \eps_j=(e^{-j}/B_j)^{1/d}.
\]
Thus the normalized shape $R_j$ consists of a private mask $X\times(0,1)^{d-1}$ of measure $(1+o(1))/B_j$ and the $2^d$ corner cubes of side $\eps_j$. Require the single-mask tests through $B_j^2$, relative frequency error at most $1/j$ and the same net condition on $X$. In particular $B_j|R_j|\to1$. For any active list at this stage the Fubini bound is $2^d t/|R_j|$.

When $j>\log t+C'_d$, with $C'_d$ fixed large, the corner cubes supply less than $1/(2t)$ of the average. In this range the coefficient is at most $C''_d t\ell(t)$ with a constant independent of $K$. Here are details of uniformity. Start late enough that $B_j\eps_j\le1$, $1/2\le B_j|R_j|\le2$ and $j+2\le B_j^2$. These conditions hold for each fixed $K$. Project a unit translation block as in \eqref{stage17}, keeping the whole projected union for the assigned weights. Each fine shift bin has weight at most $2|X|+2(\eps_j+\delta_j)\lesssim1/B_j$, where $\delta_j<\eps_j/10$ is the mesh. For $p=\max(2,\lceil\log t\rceil)\le B_j^2$, the private estimate in Theorem~\ref{finitepositive} therefore applies with $\theta=c\log(e+p)$ for an absolute $c>0$. Indeed only the bound on the bin weight, the total assigned length and the single-mask product tests enter that moment estimate. The normalized private integral multiplied by $B_j$ exceeds $2^{-d-1}/t$ after projection. H\"older and bounded overlap give the asserted coefficient, restricting the original input to the retained union of the stage.

Choose $K_d$ greater than one and both uniform constants in \eqref{stage17} and the preceding private estimate. For $K>K_d$ the limsup of the enlarged coefficients divided by $t\ell(t)$, taking the supremum over stages first, is at most $K$. Indeed for the remaining auxiliary stages $j\le\log t+C'_d$ use
\[
 \frac{2^d}{|R_j|}\sim K\ell(e^j),\qquad
 \ell(e^{C'_d}t)/\ell(t)\longrightarrow1 .
\]
Remove a fixed finite prefix before taking this limit so that both the relative errors and $\alpha_s-1$ are arbitrarily small. Each fixed stage costs $O_s(t)$ by enclosure and ordinary cubes cost $O_d(t)$. Disjointness is essential here since the two uniform bounds are of the same order as the target. Finite exhaustion proves the upper limit and density.

For the reverse inequality take $j=\lfloor\log t-C\rfloor$ with $C>(d+2)\log 2$ and fix $0<\eta<1$. A cube of volume $(1+\eta)|R_j|/t$ centered at zero has side less than $\eps_j/2$ in normalized coordinates since the ratio of its volume to $\eps_j^d$ is at most $4e^{-C}$. As in the corner test of Theorem~\ref{transbad}, translations placing it in a corner cover volume at least $2^d(1-2\eps_j)^d$, since the available horizontal displacement exceeds $\eps_j/2$ and the private mask is $\eps_j/10$-dense. Scaling both input and translates to the prescribed size preserves the ratio. Thus
\[
 \liminf_{t\to\infty}\frac{\Phi_\B(t)}{t\ell(t)}
 \ge\lim_{t\to\infty}\frac{2^d(1-2\eps_j)^d}{(1+\eta)|R_j|\ell(t)}
 =\frac K{1+\eta}.
\]
Let $\eta\downarrow0$. The main-stage witness remains native and divergent. Again the corner prototypes are noncubes at all sufficiently late stages and the noncube diameters form a countable set. Hence the basis lacks full dilation invariance.
\end{proof}

\begin{corollary}[Both signs with a common asymptotic equivalent]\label{both17}
For every $d$ and $K>K_d$ in Theorem~\ref{negativeendpoint} there is also a positive translation-invariant basis in $\R^d$ with $\Phi(t)\sim Kt\ell(t)$. Conversely, for any basis satisfying the hypotheses of Theorem~\ref{transgap} and failing weak type $(1,1)$,
\[
                       \liminf_{t\to\infty}\frac{\Phi(t)}{t\ell(t)}\ge1 .
\]
\end{corollary}
\begin{proof}
Keep just the auxiliary stages and ordinary cubes. Both asymptotic estimates still hold. To verify positivity, fix $\eta>0$. For a finite list in a normalized unit translation block, assign the volume of its union $U$ to the first covering translates, with weights $w_u$ of sum $W=|U|\le2^d$. Put
\[
 Z=B_j\sum_u w_u\ind_{u+(X\times(0,1)^{d-1})}.
\]
In a first-coordinate mesh bin the assigned volume is at most $2^{d-1}$ times the swept projected length, hence $O_d(1/B_j)$. Majorize the transverse factors by their common enclosing cube. The fine-mask estimate of Theorem~\ref{finitepositive} gives $\|Z\|_1\lesssim_d W$ and $\|Z\|_p\lesssim_d F_p W^{1/p}$ for integers $2\le p\le B_j^2$, with $F_p=p/\log(e+p)$. For larger $p$ use $Z\le 2^dB_j$ and the first moment. The rearrangement argument there applies with these constants. If all private contributions to the averages of $h\ge0$ exceed $\eta$, then $\int_U h Z\gtrsim\eta W$, so $|U|\lesssim_{d,\eta}\int_U h\ell(h)$. Sum over blocks and disjoint retained stages as before.

The relative volume of the corner cubes is at most $C_d^* e^{-j}$ for a fixed dimensional constant $C_d^*$. On $h\le \eta e^j/C_d^*$ their total contribution is at most $\eta$. Above this threshold $B_j\lesssim_{d,K,\eta}\ell(h)$, so their remaining contribution is bounded by a constant times the enclosing cube average of $h\ell(h)$. By the cube maximal inequality these estimates give
$|\{M_\B h>3\eta\}|\lesssim_{d,K,\eta}\int h\ell(h)$. Here the cube maximal estimate also controls the ordinary cubes themselves, since $\ell\ge1$. For a native input the tail integral of $h\ell(h)$ tends to zero by the established halo equivalent. Bounded truncations differentiate by density, which proves positivity.

For the universal lower bound repeat the Poisson argument in Theorem~\ref{transgap} with intensity $\tau/(m|G_i|)$ for fixed $0<\tau<1$. Now write $a_k=\Prob\{\operatorname{Poisson}(\tau)\ge k\}$. For $0<\eps<1$ take the parameter in \eqref{translist} so small that the variance bound $\tau\eta$ is below $\eps^3 a_{k-1}^2$. The inserted copy is active at $(1-\eps)a_{k-1}$ with probability at least $1-\eps$. The expected active volume counted with multiplicity is at least $(1-\eps)\tau|Q'|$. Since $\E N^2=\tau(1+\tau)$, the same Cauchy--Schwarz estimate and large-box limit give, for $t_k=((1-\eps)a_{k-1})^{-1}$,
\[
 \Phi(t_k)a_k\ge\frac{(1-\eps)^2\tau}{1+\tau},\qquad
 \frac{\Phi(t_k)}{t_k}\ge\frac{(1-\eps)^3 k}{1+\tau},
\]
where $ka_k\le\tau a_{k-1}$. The Poisson series gives $a_k\sim e^{-\tau}\tau^k/k!$, hence $\ell(t_{k+1})\sim k$. Monotonicity of $\Phi(t)/t$ interpolates between consecutive $t_k$. Let $\eps,\tau\downarrow0$ after taking the lower limit.
\end{proof}

The coefficient one obtained by testing a single inserted copy is a lower bound. The next section determines the sharp value by changing the test and the construction.

\section{The optimal coefficient under translations}\label{optimaltrans}

A single inserted copy in Corollary~\ref{both17} gives coefficient one. An insertion consisting of several translates can do better. The input is counted on their common intersection and the output is measured on their union.

\begin{theorem}[Sharp coefficient]
Let\label{sharpcoefficient} $d\ge1$. If a translation-invariant Busemann--Feller basis in $\R^d$ has finite halo at every finite argument and its maximal operator fails weak type $(1,1)$, then
\begin{equation*}\tag{4.a}\label{optimalbound}
              \liminf_{t\to\infty}\frac{\Phi_\B(t)}{t\ell(t)}\ge 2^d .
\end{equation*}
For every $K\ge2^d$ there are both a positive and a negative translation-invariant density basis of finite unions of open boxes in $\R^d$ with
\[
                 \Phi_\B(t)\sim Kt\ell(t)
                      \sim K\,\frac{t\log t}{\log\log t}.
\]
For the negative example one compactly supported nonnegative native input has infinite upper derivative throughout $[0,1]^d$. In particular coefficient one is impossible for a negative basis.
\end{theorem}

\subsection{From a common intersection to a lower bound}

\begin{lemma}[Insertion of several translates]\label{multicopy}
Suppose there are constants $b\ge1$, $0<c<1$ and an integer $n$ such that for every region $G$ one can choose a family of at most $n$ translates with common intersection of volume at least $c|G|$ and union of volume at least $b|G|$. Under the hypotheses of the first assertion of Theorem~\ref{sharpcoefficient}, the lower limit in \eqref{optimalbound} is at least $b$.
\end{lemma}
\begin{proof}
Use the arbitrarily small bounds $\eta$ in \eqref{translist} supplied by Theorem~\ref{transgap}. For every $G_i$ in the list choose such a union $O_i$ and a Borel subset $H_i$ of the common intersection of measure exactly $c|G_i|$. Translate each configuration as a whole so that one of its constituents is $G_i$. Thus $H_i\subset G_i$. In particular $c_{H_i}\le c_{G_i}$. Put
\[
 b_*=\frac1m\sum_i |O_i|/|G_i|\in[b,n].
\]
Fix $0<\tau,\eps<1$. Repeat the center construction of Theorem~\ref{transgap} with intensities $\tau/(m|G_i|)$, choosing the enclosing margin $D$ large enough for all the $O_i$. At each center of type $i$ place both $H_i$ and $O_i$ with that center. In $Q$ the respective counts $N_H,N_O$ have Poisson means $\tau c,\mu=\tau b_*$. They may be dependent.

Let $a_k=\Prob\{\operatorname{Poisson}(\tau c)\ge k\}$, $E=Q\cap\{N_H\ge k\}$, and $t_k=((1-\eps)c a_{k-1})^{-1}$. Insert the whole configuration of type $i$ at $u\in Q'$ and recompute $E$. Then $|E\cap(u+H_i)|/|G_i|$ has mean $c a_{k-1}$ and variance at most
\[
 \frac{\tau}{m}\sum_j
       \frac{\int c_{H_i}c_{H_j}}{|G_i|^2|G_j|}\le\tau\eta .
\]
Indeed the two-point common center calculation uses $H_j$ for the remaining process, and both inserted test points range over $u+H_i$. The normalization uses $|G_i|$ throughout. Take $\tau\eta<\eps^3 c^2 a_{k-1}^2$. With probability at least $1-\eps$ the tested fraction exceeds $1/t_k$, so every constituent translate is active.

For the original process count $O_i$ once for each successful center in $Q'$. By the insertion identity of Theorem~\ref{transgap} the expected sum of these volumes is at least $(1-\eps)\mu|Q'|$. Their multiplicity is bounded by $N_O$ and their finite union lies in the halo of $E$. Its volume is therefore at most $\Phi_\B(t_k)|E|$ in each realization, also when $|E|=0$. Apply Cauchy--Schwarz in space and probability to the indicator of this finite union times $N_O$. This estimate uses no independence of the input and output counts. Since $\E|E|=a_k|Q|$ and $\E N_O^2=\mu+\mu^2$,
\[
 (1-\eps)^2\mu^2 |Q'|^2\le
    \Phi_\B(t_k)a_k |Q|^2(\mu+\mu^2).
\]
Sending the box size to infinity gives
\[
 \Phi_\B(t_k)a_k\ge(1-\eps)^2\frac{\mu}{1+\mu},\qquad
 \frac{\Phi_\B(t_k)}{t_k}\ge(1-\eps)^3\frac{b}{1+\tau b}\,k .
\]
Here $ka_k\le\tau c a_{k-1}$ and $v/(1+\tau v)$ increases. The list may depend on $k$, but the test heights depend only on $k,\eps,\tau,c$. As in Corollary~\ref{both17}, $\ell(t_{k+1})\sim k$. Interpolate by thinning and then let $\eps,\tau\downarrow0$.
\end{proof}

Already two translates exclude coefficient one in every dimension. Indeed $c_G$ is continuous, equals $|G|$ at zero and vanishes sufficiently far away. Choose $z$ with $c_G(z)=c|G|$. Then $G$ and $G+z$ have union of measure $(2-c)|G|$. Apply Lemma~\ref{multicopy} and let $c\downarrow0$. For products of one-dimensional sets the coordinatewise construction gives $2^d$ by using all combinations. The next argument gives the same bound without any product assumption.

\subsection{A uniform common intersection for arbitrary shapes}

\begin{lemma}[Expected union of translates]\label{expected18}
Given $d$ and $\zeta>0$, for all sufficiently large $n=n(d,\zeta)$ the following holds. If measurable $A,B\subset\R^d$ satisfy $0<|B|\le|A|<\infty$ and $u_1,\ldots,u_n$ are independent and uniform on $A$, then
\[
                 \E\big|\textstyle\bigcup_{i=1}^n(B+u_i)\big|
                  \ge(2^d-\zeta)|B|.
\]
\end{lemma}
\begin{proof}
We use the ball comparison of Balister, Bollob\'as, Leader and Tiba \cite[Theorem 1.1]{bblt}. For clarity, set $f=\ind_A*\ind_B/|A|$ and $P_n(s)=1-(1-s)^n$. The expectation equals $\int P_n(f)$. Let $f_0$ be the corresponding convolution for centered balls of the same volumes. For $v>0$ let $D_v=\{f>v\}$ and write $D_v^*$ for its centered rearrangement. We use the classical Riesz--Sobolev inequality \cite[(1)]{rieszsob}. For measurable sets $A,B,C$ of finite measure it gives
$\int_C\ind_A*\ind_B\le \int_{C^*}\ind_{A^*}*\ind_{B^*}$,
where stars denote centered balls of the same measures. Here $A,B$ satisfy these hypotheses and $|D_v|\le |B|/v$ by Fubini. Applying the inequality with $C=D_v$ gives
\[
 \int(f-v)_+=\int_{D_v}(f-v)\le\int_{D_v^*}(f_0-v)\le\int(f_0-v)_+ .
\]
Both convolutions are normalized so that $\int f=\int f_0=|B|$. The direction for the concave function $P_n$ follows from
\[
  \int P_n(f)=n\int f+\int_0^1 P_n''(v)\int(f-v)_+\,dx\,dv
              \ge\int P_n(f_0).
\]

It suffices to treat $0<\zeta<1$. Write $L=2^d$, $h=\zeta/(dL)$, $\gamma=(h/2)^d/(2L)$ and take $n\ge\gamma^{-1}\log(2L/\zeta)$. For $r=|B|/|A|\le1/(2L)$ use $f\le r$ and the decrease of $P_n(s)/s$ to get $\int P_n(f)\ge 2L(1-e^{-n/(2L)})|B|$. Otherwise scale the comparison balls so that the $B$-ball has radius one. The $A$-ball has radius at least one and volume at most $2L$ times that of the unit ball. For $|x|<2-h$ the overlap in the convolution contains the ball of radius $h/2$ about $x/2$. Hence $f_0(x)\ge\gamma$ there, and the expectation divided by $|B|$ is at least
\[
 (2-h)^d(1-e^{-n\gamma})\ge(L-\zeta/2)(1-\zeta/(2L))\ge L-\zeta .
\]
\end{proof}

\begin{lemma}[Common intersection and large union]\label{common18}
For every $d$ and $0<\xi<1$ there are $n\in\N$ and $c>0$ depending only on $d,\xi$ such that every bounded nonempty open $G\subset\R^d$ admits translations $u_i$ with
\begin{equation*}\tag{4.b}\label{gain18}
 \big|\textstyle\bigcap_{i=1}^n(G+u_i)\big|\ge c|G|,\qquad
 \big|\textstyle\bigcup_{i=1}^n(G+u_i)\big|\ge(2^d-\xi)|G| .
\end{equation*}
\end{lemma}
\begin{proof}
Write $L=2^d$ and fix $n\ge2L$ large enough in Lemma~\ref{expected18} with $\zeta=\xi/4$. Normalize $|G|=1$ inside this geometric proof. Scaling the resulting translations back establishes the original statement. Set
\[
 h(v)=|G\cap(G+v)|,\quad S_a=\{v:h(v)>a\},\quad
 \beta=1/(2n),\quad V=|S_\beta|>0 .
\]
The following estimates must be uniform even for arbitrarily small $V$. Let
\[
 N_a(x)=G\cap(x+S_a),\qquad f_a(x)=|N_a(x)|,\qquad
 m_a=V^{-1}\int_G f_a,\qquad 0<a\le\beta.
\]

\smallskip\noindent\emph{A finite choice of thresholds.}
Choose
\[
 0<\rho<\min\left\{\frac{\beta}{4},
       \frac{\xi}{4\{L+n^2(1+16/\beta)\}}\right\},\qquad
 \Delta=\frac{\rho^2}{2n},\qquad m=1+\lceil(n+1)/\Delta\rceil .
\]
Starting at $a_1=\rho/2$, take
\[
 C_j=1+\left\lceil n(n-1)a_j^{-n}\right\rceil,\qquad
 a_{j+1}=\min\left\{a_j/2,\rho^2/(4C_j^2)\right\}
 \quad(1\le j<m),
\]
with $C_m$ defined by the same formula. Put $C=C_m$. The positive fraction we will use is
\[
 c=\min\left\{a_m^n/4,\ \rho^2/(4C^{n+2}),\
           \frac{\xi\rho}{4n}\left(\frac{\beta}{2C}\right)^n\right\}.
\]
Suppose to the contrary that \eqref{gain18} fails for these choices.

\smallskip\noindent\emph{The sizes of the neighborhoods.}
For each $a=a_j$ we have
\begin{equation*}\tag{4.c}\label{sizes18}
 |S_a|\le C_j V,\qquad
 |\{x\in G:f_a(x)>nV\}|\le c C_j^n,\qquad m_a\le n+1 .
\end{equation*}
Call shifts separated if their pairwise differences are outside $S_\beta$. Any $n$ separated shifts give union volume at least $n-\binom n2\beta>L$. If $S_a$ contains $C_j$ separated shifts, sample $n$ times from them independently with replacement. By Jensen's inequality on $G$, the expected common intersection inside $G$ is at least $a^n$. The contribution of repetitions is at most $\binom n2/C_j<a^n/2$, and that of distinct samples is at most $c\le a^n/4$ by the assumed failure. This contradiction gives the first bound by covering $S_a$ with translates of $S_\beta$ about a maximal separated family.

For $f_a(x)>nV$, choose successively $n$ separated shifts from $(x-G)\cap S_a$. Its measure is $f_a(x)$ by symmetry. At each step at most $(n-1)V$ is forbidden, so the measure of ordered choices is at least $V^n$. Each such tuple has common intersection of measure less than $c$. Fubini bounds the exceptional measure by $c|S_a|^n/V^n$. Since $f_a\le C_jV$ everywhere, $m_a\le n+c C_j^{n+1}\le n+1$.

\smallskip\noindent\emph{An almost transitive relation.}
The sequence $m_{a_j}$ is nondecreasing, so some consecutive $a=a_j$, $a'=a_{j+1}$ have $m_{a'}-m_a\le\Delta$. Write $S=S_a$ and join $x,y\in G$ when $x-y\in S$. The measure of ordered triples with two edges from $x$ and a missing edge between $y,z$ is
\[
 T=\int_G\int_{N_a(x)}\int_{N_a(x)}
                   \ind_{\{y-z\notin S\}}\,dz\,dy\,dx
 \le a'|S|^2+\int_G f_a(y)(f_{a'}(y)-f_a(y))\,dy .
\]
For the first term fix $y-x,z-x\in S$. If $h(y-z)\le a'$, the possible $x$ have measure at most $a'$. Otherwise the missing pair lies in the difference of the two neighborhoods of $y$, with at most $f_a(y)$ choices in measure for the center. Outside the exceptional set in \eqref{sizes18} use $f_a\le nV$. On that set both functions are at most $CV$. Hence
\[
 \frac{T}{V^2}\le a'C_j^2+n(m_{a'}-m_a)+cC^{n+2}
              \le \rho^2/4+\rho^2/2+\rho^2/4=\rho^2.
\]

\smallskip\noindent\emph{A partition cutting few edges.}
Choose a set $P\subset G$ of measure $\rho$ where $f_a$ takes its largest values, splitting a level set if necessary. For a threshold $s$ we have $f_a\ge sV$ on $P$ and $f_a\le sV$ on $G'=G\setminus P$, up to null sets. In fact $f_\beta\le V$, $f_\beta\le f_a$, and $\int_G f_\beta=\int_{S_\beta}h\ge\beta V$. Splitting this integral over $P$ and $G^\prime$ gives $\beta\le\rho+(1-\rho)s$, hence $s\ge\beta/2$.

Partition $G'$ into countably many pieces $B_i$ of measure at most $sV$ so that
\begin{equation*}\tag{4.d}\label{cut18}
 \sum_{i\ne j}\int_{B_i}\int_{B_j}\ind_S(y-z)\,dz\,dy\le 8\rho V.
\end{equation*}
To do so put $N(y)=G'\cap(y+S)$. Separate the points with $|N(y)|<\rho V$ into measurable pieces of measure at most $sV$. Ordered edges incident to them cost at most $2\rho V$. Draw independent uniform points from all of $G'$, including the low-degree set. Assign each remaining $y$ to the first sampled point in $N(y)$. For each such $y$ the probability of remaining unassigned after $l$ draws is at most $(1-\rho V/|G^\prime|)^l$. Thus almost surely the unassigned set is null by Fubini, and every sampled point satisfies $f_a\le sV$ by countable subadditivity. Each class lies in the neighborhood of its sampled point by symmetry of $S$, so its measure is at most $sV$. For two remaining points the probability of separation is
\[
 \frac{|N(y)\triangle N(z)|}{|N(y)\cup N(z)|}
 \le\frac{|N(y)\triangle N(z)|}{\rho V}.
\]
The integral of the numerator over ordered edges in $G'$ is at most $2T$, by counting the third point in each of the two set differences. Thus the expected total cut is at most $2\rho V+2T/(\rho V)\le4\rho V$, proving \eqref{cut18} for some realization. Ignore null pieces.

\smallskip\noindent\emph{Sampling the shifts.}
Choose $x$ uniformly in $P$ and then $u_1,\ldots,u_n$ independently and uniformly in $A=(x-G)\cap S$, of measure $f_a(x)\ge sV$. For each such $x$, we have $|A|\ge|B_i|$ for every piece. Lemma~\ref{expected18} bounds from below the expected union of the $n$ translates of each $B_i$. To sum these inequalities put $g_i=\ind_{B_i}*\ind_A/|A|$. For different pieces, translates by the same shift are disjoint. For two distinct shift indices the expected pairwise intersection is $\int g_i g_j$. We have
\[
 \sum_{i\ne j}\int g_i g_j
 =\frac1{|A|^2}\sum_{i\ne j}\int_{B_i}\int_{B_j}c_A(y-z)\,dz\,dy
 \le a+\frac{8\rho V}{|A|}.
\]
Indeed off $S$ summing first over the pieces and including the diagonal gives the numerator bound $\int_{\R^d\setminus S}c_{G'}(v)c_A(v)\,dv\le a|A|^2$, since $c_{G'}\le h\le a$ there and $\int c_A=|A|^2$. On $S$ apply \eqref{cut18} and $c_A\le|A|$. The first two terms of inclusion-exclusion, or finite truncation followed by a limit, give
\[
 \E\big|\textstyle\bigcup_{k=1}^n(G+u_k)\big|
 \ge (L-\xi/4)(1-\rho)-n^2(a+16\rho/\beta)>L-\xi/2
\]
by the choice of $\rho$ and $a<\rho$.

Finally the probability that the common intersection has volume below $c$ is bounded by
\[
 \frac{c|S|^n}{\rho(sV)^n}\le \frac c\rho(2C/\beta)^n
       \le \xi/(4n).
\]
Indeed for each such tuple in $S^n$ the eligible conditioning points $x\in P$ lie in that intersection. The joint density of $x$ and the tuple is bounded by $1/(\rho(sV)^n)$ on its support. Integrate over $x$ and then over the tuples. The union always has volume at most $n$. On the complementary event it has volume less than $L-\xi$ by assumption. Thus its expectation is at most $L-3\xi/4$, a contradiction.
\end{proof}

Combining Lemmas~\ref{multicopy} and~\ref{common18} and sending $\xi\downarrow0$ proves \eqref{optimalbound}. A negative basis cannot have weak type $(1,1)$, since finite native integral implies $L^1$ integrability and a weak bound would give differentiation by continuous approximation.

\subsection{The sharp upper estimate for the ordinary cells}

We now construct examples attaining the lower coefficient. The enlargement in the rounding argument of Lemma~\ref{block17} is harmless for two-sided comparison but costs a fixed factor. For the ordinary cells we keep the fractional position inside the mesh until after taking the moment. For the rare cells we make the entire cost negligible.

\begin{lemma}[Ordinary cells at real shifts]\label{ordinary18}
Consider a normalized stage with finitely many shapes $R_v\subset(0,1)^d$, $r_v=|R_v|>0$. Its ordinary parts are
$P_v=X_v\times(0,1)^{d-1}\subset R_v$, where $X_v$ consists of cells on the grid of mesh $1/m$. Each cell has at most one ordinary label $v$. Suppose the following estimates hold with a fixed constant $C$.
\begin{enumerate}
\item The formal symbol has label $v$ with probability $q_v\le C r_v$ and no ordinary label with the remaining probability. For products of $k$ translated ordinary indicators on the line, $1\le k\le p$, with repetitions allowed and with shifts in $\{0,1/m,\ldots,1\}$, the integral is at most $C$ times the formal expectation. Distinct shifts have independent symbols, with a single symbol at each shift.
\item For any collection of translates of a fixed $R_v$ whose first translation coordinates range over an interval of length $1/m$ and whose transverse translation vectors lie in a cube of side one, the union volume is at most $A r_v$, where $1\le A\le C$.
\end{enumerate}
Let $p\to\infty$ be integral. For any finite list $u+R_v$ with union $U$ assign each point to its first covering member. Let $w_i$ denote the assigned volumes and $W=|U|$. With $u_i,v_i$ the corresponding parameters put
\[
                    Z=\sum_i \frac{w_i}{r_{v_i}}\ind_{u_i+P_{v_i}} .
\]
Then uniformly in the stage and list
\begin{equation*}\tag{4.e}\label{ordinarymoment}
          \|Z\|_p\le (1+o(1))\,\frac{A p}{e\log p}\, W^{1/p}.
\end{equation*}
\end{lemma}
\begin{proof}
Write $\gamma_i=w_i/r_{v_i}$. Distinguish the first factor in $\int Z^p$ by expanding it as $\sum_i\gamma_i\int_{u_i+P_{v_i}} Z^{p-1}$. For this summand retain in $Z$ only indices $j$ with $\|u_j-u_i\|_\infty\le1$, since all other products vanish. The assigned pieces for these indices lie in a cube of side three, so their weights sum to at most $3^d$.

Fix the transverse coordinate $x'$ in the transverse cube of member $i$, and retain only indices whose transverse cubes contain $x'$. Write $x_1=(z+y)/m$ with $z\in\mathbb Z$, $0<y<1$. Apart from boundaries the cell read by member $j$ is indexed by
\[
                  z-a_j,\qquad a_j=\lceil m u_{j,1}-y\rceil .
\]
Here cell indices start at zero. In the formal model put an independent symbol at each distinct $a_j$, writing $I_j$ for the indicator that its symbol has ordinary label $v_j$. For this fixed $y,x'$ the integral in the first coordinate uses the sum over $z$ divided by $m$, followed by integration in $y$. The normalized sum for each monomial with the first factor present is bounded by $C$ times its formal expectation. Indeed, a span of the participating $a_j$ at least $m$ gives zero actual product. Otherwise subtract their minimum and use the first hypothesis. The grid product integral equals the normalized sum, since the integer-shift product is constant on each cell. This argument applies after expanding the power even for lists with more than $p$ distinct shifts.

Put $Y_a=\sum_{j:a_j=a}\gamma_j I_j$ over the retained indices. All the formal symbols here refer to one fixed choice of phase and transverse point. The index $a$ depends on the phase, and all occurrences reading it use the same symbol. At a given $a$ at most one label contributes. The first coordinates of its translations lie in an interval of length $1/m$, and the transverse origins lie in $x'-(0,1)^{d-1}$. The disjoint assigned pieces are contained in this swept union, so $0\le Y_a\le A$. Also
\[
                  \sum_a\E Y_a\le C\sum_j w_j\le C3^d .
\]
This uses the original weights even after the restrictions. For $\theta>0$, by independence across sites and the chord bound for the exponential,
\[
 \E\left[I_i\exp\left(\theta\sum_aY_a\right)\right]
 \le q_{v_i} e^{A\theta}\exp\big((C3^d/A)(e^{A\theta}-1)\big).
\]
The site of the distinguished factor was bounded by $I_i e^{A\theta}$ before multiplying the other expectations.

Extract the term of order $p-1$, integrate over $y$ and the transverse cube of volume one, and sum using $\sum_i\gamma_i q_{v_i}\le CW$. With $\theta=(\log p-2\log\log p)/A$ for large $p$ this gives
\[
   \int Z^p\le C^2 W(p-1)!\,\theta^{1-p}
       \exp\big(A\theta+(C3^d/A)e^{A\theta}\big).
\]
The exponent is $o(p)$ uniformly for fixed $C,d$. Stirling's formula proves \eqref{ordinarymoment}. For later use, the same argument at order two gives
\[
 \int Z^2\le C^2(A+C3^d)W .
\]
Indeed $\E[I_i\sum_aY_a]\le q_{v_i}(A+C3^d)$ by separating the site of $I_i$. This estimate needs product tests only through order two.
\end{proof}

Consequently if every member has ordinary integral greater than $r_{v_i}/s$ on $E$, and $p=\lceil\log s\rceil\to\infty$, then
\begin{equation*}\tag{4.f}\label{ordinarycost}
                   |U|\le(A+o(1))s\ell(s)|E\cap U| .
\end{equation*}
Indeed $W/s<\int_{E\cap U}Z$ for a nonempty list. H\"older raises the coefficient $s(1+o(1))A p/(e\log p)$ to $p/(p-1)$. The extra factor tends to $e$, exactly canceling the denominator $e$ in \eqref{ordinarymoment}.

\subsection{The rare cells and the matching examples}

Use the main stages of Section~\ref{sharptranslation} with the following two changes. Take
\[
        W_j=2^{\lfloor\log_2(X_j/(\sqrt D\log X_j))\rfloor}
\]
and require \eqref{site17} through $B^2$ distinct offsets. All sizes $M,M_i,B$ and the partitions are formed using these new $W_j$. The three spacing bounds still hold. The counting argument of Lemma~\ref{partition17} needs only $DJ\log(M_D+1)=o(W_1)$, and Lemma~\ref{prune17} is unchanged. For the strengthened tests replace the bound $2B/m$ on a change by $B^2/m$ and the polynomial degree $2B$ by $B^2$. At fixed $D$ the same concentration proof applies.

\begin{lemma}[Cost of the rare cells]\label{rarecost}
Put $G_{ir}^{\mathrm{rare}}=G_{ir}\cap\bigcup_j E_j$ for the rare part of a label in the modified stage. For a finite list of real shifts $0\le u<1$ of the full shapes on the line, with union $U$, suppose $0\le f\le1$ and
\[
              \int_{u+G_{ir}^{\mathrm{rare}}} f>|G_{ir}|/s,\qquad s>1
\]
for every member. Then, uniformly over large $D$ and all $s$,
\[
                 |U|\lesssim D^{-1/2}s\ell(s)\int_U f .
\]
\end{lemma}
\begin{proof}
Use the restriction, lattice rounding, deduplication and prefix selection of Lemma~\ref{block17}. Round using the integral on the rare cells, covered by the two adjacent translates of those same cells. The full copies still give $|U|\lesssim W$, where $W\le2$ is the prefix weight. Put $p=\max(2,\lceil\log s\rceil)$ and $F_p=p/\log(e+p)$. If $p>B^2$, then $B\lesssim F_p/\sqrt D$ since $\sqrt D\log(e+B^2)/B\to0$, so one original copy suffices.

For $p\le B^2$ the same tail estimate permits deletion of $X_j>2p$. Indeed the omitted length on each rounded copy is $o(e^{-p}b_i)$, whereas its integral on all rare cells exceeds $|G_{ir}|/(2s)\gtrsim b_i/s$. If no type remains, activity is impossible. Otherwise $p\ge X_1/2$, so $F_p/\sqrt D\ge1$ for large $D$. Keep at least $3W/4$ by the same selection. The last remaining column satisfies $W_{j_*}\lesssim F_p/\sqrt D$. The earlier types at nonsparse shifts now contribute at most
\[
           2D^2J^8 W_{j_*-1}\lesssim F_p/\sqrt D ,
\]
with zero if $j_*=1$. At every other counted type the path bound is $34W_j$. Use $\theta=\sqrt D\log(e+p)/1000$. Then $34\theta W_j\le X_j/2$ since $\log(e+B^2)\le6\log X_1$. The ordinary contribution is absent. At every nonempty shift,
\[
   \E(e^{\theta Z_a}-1)\le\sum_j e^{-X_j/2}\le 1/B\le w_a.
\]
Therefore $\E(e^{\theta\sum Z_a}-1)\le We^W$ and \eqref{site17} gives $\|Z\|_p\lesssim (F_p/\sqrt D) W^{1/p}$. Set $I=\int_U f$. The retained translates each contribute at least a constant times $b_i/s$ on their remaining rare cells. Summing and applying H\"older gives
\[
 W/s\lesssim (F_p/\sqrt D)\big(W^{1/p}I^{1-1/p}+I\big).
\]
For $I\ge W$ use $F_p/\sqrt D\ge1$. Otherwise the first term dominates, and $(sF_p/\sqrt D)^{1/(p-1)}$ is bounded above. This proves the bound for the whole output union.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{sharpcoefficient}]
Fix $K\ge2^d$. Use the modified main stages with the same prisms and prescribed sizes as in Theorem~\ref{negativeendpoint}. For the ordinary parts the first hypothesis of Lemma~\ref{ordinary18} holds through $B^2$ by \eqref{site17}, since $q_v\le b_i\lesssim |G_{ir}|$. The second holds with $A=2^d$. A horizontal sweep by one mesh costs at most twice the length of the entire label, and the transverse enclosure has volume $2^{d-1}$.

For $0<\eta<1/2$ split an active list with union $U$ into members with ordinary contribution above $(1-\eta)/t$ and the rest. The latter have rare contribution above $\eta/t$. In both estimates first restrict to $E\cap U$. With $s=t/(1-\eta)$ the first list costs at most $(2^d+o(1))s\ell(s)|E\cap U|$ by \eqref{ordinarycost} when $p=\lceil\log s\rceil\le B^2$. For $p>B^2$ the enclosing cube of side two centered at each output point contains an active member. Fubini bounds the coefficient by $C_d tB=o(t\ell(t))$ uniformly in this range as $t\to\infty$, since $B<\sqrt p$. For the other list project in unit translation blocks as in \eqref{stage17} and use Lemma~\ref{rarecost} at $2^{d-1}t/\eta$. Its cost is at most
\[
                 C_{d,\eta}D^{-1/2}t\ell(t)|E\cap U| .
\]
Remove first any fixed finite prefix of stages at cost $O(t)|E|$ with a prefix-dependent constant. Then let $t\to\infty$, send the starting $D$ of the tail to infinity and finally let $\eta\downarrow0$. This gives normalized upper limit at most $2^d$ for the supremum of the main-stage coefficients. At bounded $t$ the estimates are finite uniformly in the stages, using the second moment for the ordinary term.

For the auxiliary shapes $R_j$ of Theorem~\ref{negativeendpoint} use $B_j=\lceil 2^{-d}K\ell(e^j)\rceil$ with the same corner cubes. When $j\le\log t+\sqrt{\log t}$ use $2^dt/|R_j|$, which gives normalized upper limit at most $K$ since $\ell(t\exp(\sqrt{\log t}))/\ell(t)\to1$. For later $j$ the corner contribution is $O_d(e^{-j})=o(1/t)$ uniformly. The private mask is the only ordinary label, with $q=1/B_j\lesssim |R_j|$ and product tests through $B_j^2$. Its mesh is $\delta_j<\eps_j/10$. For the full shape the swept volume divided by $|R_j|$ is at most
\[
  2^{d-1}\frac{2|X|+2(\eps_j+\delta_j)}{|R_j|}
          \le 2^d+o(1),
\]
since $B_j\eps_j\to0$. For large $t$ apply \eqref{ordinarycost} with $s=t/(1-C_d^*e^{-\sqrt{\log t}})$, taking $C_d^*$ large enough for the corner bound. Here $\lceil\log s\rceil\le B_j^2$ uniformly in the late range since $B_j^2/j\to\infty$. Thus the late stages also have normalized upper limit at most $2^d$.

The disjoint retained unions and the factors $\alpha_s\to1$ from Theorem~\ref{negativeendpoint} give the maximum of these upper bounds. The corner test there gives lower limit $K$, including when $K=2^d$. At any fixed height, sufficiently late auxiliary stages have corner contribution below $1/(2t)$, so the ordinary second moment suffices there as well. Finiteness at every height and the cube estimate give density. The auxiliary stages and ordinary cubes alone give the positive example by the private and corner estimates in Corollary~\ref{both17}, which require only fixed $K>0$.

For the negative example use the main-stage heights
\[
                      H_j=\frac{e^{X_j}}{\sqrt D\,J W_j}.
\]
Now $\ell(H_j)\lesssim\sqrt D\,W_j$, so the total cost on the disjoint rare sets is $O(1)$. At every label the average is bounded below by a constant times
\[
             \frac{J}{2^i}\frac{D2^i}{\sqrt D\,J}=\sqrt D .
\]
Since $K$ is fixed, the gauge $t\ell(t)$ is comparable to the native halo on the full half-line. The same tiling and supremum argument as in Theorem~\ref{negativeendpoint}, with multipliers $Cq/\sqrt{D(q)}$ summable, gives the stated witness, including the null set of faces. This proves the theorem.
\end{proof}

In particular the possible finite positive limits of $\Phi_\B(t)/(t\ell(t))$ under translations form $[2^d,\infty)$ for each sign. For a positive limit weak type $(1,1)$ is impossible, so the lower bound applies to either sign. We next retain this coefficient while making the two halos identical at every height below every positive diameter cutoff.

\section{Exact halo coincidence at every one-sided diameter cutoff}\label{coincidence}

For $0<\rho<\infty$ let $\Phi_\B^{<\rho}$ and $\Phi_\B^{>\rho}$ denote the indicator constants with $\diam R<\rho$ and $\diam R>\rho$, respectively. Both use the strict threshold $1/t$. A common enlargement of finite configurations can identify the unrestricted halos of two bases. Contracting every negative configuration into the positive basis would also transfer its dual energy. We shall instead reproduce the indicator constants at small scales by taking large subsets of the auxiliary prototypes. The allowed loss of volume yields an exact inequality between the constants of successive finite families.

\begin{theorem}[Exact coincidence at the sharp coefficient]\label{exacthalo}
For every $d\ge1$ and $K\ge2^d$ there are translation-invariant Busemann--Feller density bases
$\B_0\subset\B_+\subset\B_-$ of finite unions of open axis-parallel boxes in $\R^d$ and a single function $\Phi$ such that for every $\B\in\{\B_0,\B_+,\B_-\}$,
\begin{equation*}\tag{5.a}\label{exacteq}
 \Phi_\B^{<\rho}(t)=\Phi_\B(t)=\Phi_\B^{>\rho}(t)=\Phi(t)
 \qquad (t>1,\ 0<\rho<\infty).
\end{equation*}
The identities also hold with non-strict diameter cutoffs. Moreover,
\[
 \Phi(t)\sim Kt\ell(t)\sim K\,\frac{t\log t}{\log\log t}
 \qquad(t\to\infty),
 \qquad \ell(t)=\frac{1+\log^+t}{\log(e+\log^+t)} .
\]
The bases $\B_0,\B_+$ differentiate the common native class. For $\B_-$ one compactly supported nonnegative native function has infinite upper derivative throughout $[0,1]^d$. The bases $\B_0$ and $\B_-$ are both recurrent.
\end{theorem}

\begin{proof}
\smallskip\noindent\emph{Constants for one family of prototypes.}
For a finite nonempty family $\mathcal R$ of prototypes in the unit cube let $C_{\mathcal R}(t)$ be the least constant in
\[
 |U|\le C_{\mathcal R}(t)|E\cap U|
\]
for finite lists of translates of its members active on $E$ at $1/t$, with union $U$. This equals the indicator halo constant for all translates. Indeed, restrict the input to $E\cap U$ in one direction and exhaust the open halo set by finite subunions in the other. The same constant applies at any one common size by a change of variables. It is $O_{\mathcal R}(t)$ by cube comparison and at least $t$ by a single test. For $1<v\le w$,
\[
                C_{\mathcal R}(v)\le (v/w)C_{\mathcal R}(w).
\]
On each atom of the finite list retain a fraction $v/w$ of the input there. Nonatomicity gives these subsets and every average still strictly exceeds $1/w$. This proves the inequality at the stated heights.

\smallskip\noindent\emph{Large subsets of one prototype.}
Let $R$ be a finite union of open boxes and let $a>1$. Take $R$ itself and all
\[
 S=R\cap O,\qquad |S|>|R|/a ,
\]
where $O$ ranges over finite unions of bounded open boxes with rational endpoints. List this countable family in increasing finite collections $\mathcal V_m$, each containing $R$, whose union is the entire family. Put $b_m=\max_{S\in\mathcal V_m}|R|/|S|<a$. For $t>1$,
\[
 C_{\mathcal V_m}(t)\le C_{\{R\}}(b_m t)
       \le (b_m/a) C_{\{R\}}(at),\qquad
 \sup_m C_{\mathcal V_m}(t)= C_{\{R\}}(at).
\]
Indeed any active $u+S$ is contained in $u+R$ active at $1/(b_mt)$. For a finite list one may first restrict $E$ to its original union. The second inequality follows by the preceding fraction argument.

For the reverse bound suppose $z=|(E-u)\cap R|/|R|>1/(at)$. Choose
\[
        1/a<c<\min(1,tz).
\]
There is a measurable subset of $R$ of volume $c|R|$ meeting $E-u$ in volume $\min(c,z)|R|>c|R|/t$. By regularity, approximate it in measure by $S=R\cap O$ as above. Both strict inequalities persist. In particular the margin $m_0=t|(E-u)\cap S|-|S|$ is strictly positive. Cover $\overline R$ by finitely many open rational boxes $Q_l$, each of volume less than $m_0$. The sets $R\cap(O\cup Q_l)$ remain eligible and active after translation by $u$, since the added volume is less than $m_0$. They cover $R$ before translation. For any finite list of active parents just one sufficiently large $m$ therefore suffices to recover its full output on the same input. This proves the equality without continuity in $t$.

\smallskip\noindent\emph{The estimates needed from the preceding sections.}
Use the modified main stages of Section~\ref{optimaltrans} and the auxiliary shapes $R_j$ there, starting at sufficiently large $D$ and $j\ge j_0$. Denote the main constants by $N_D(t)$ and the auxiliary constants by $A_j(t)=C_{\{R_j\}}(t)$. Include the index $0$ with $R_0=(0,1)^d$. In particular $A_0(t)\ge t$. Write
\[
      M(t)=\sup_D(1+D^{-1})N_D(t),\qquad
      A(t)=\sup_{j\in\{0\}\cup\{j\ge j_0\}} A_j(t).
\]
Then
\begin{equation*}\tag{5.b}\label{unif19}
 \begin{gathered}
 M(t)+A(t)<\infty\quad(t>1),\\
 \limsup_{t\to\infty}\frac{M(t)}{t\ell(t)}\le2^d,\qquad
 \limsup_{t\to\infty}\frac{A(t)}{t\ell(t)}\le K .
 \end{gathered}
\end{equation*}
These are the single-size estimates in the proof of Theorem~\ref{sharpcoefficient}. In the main tail $D\ge D_0$ the ordinary part gives upper coefficient $2^d/(1-\eta)$ and the rare part costs $O_{d,\eta}(D_0^{-1/2})$. Multiply by at most $1+D_0^{-1}$, let $D_0\to\infty$ and then $\eta\downarrow0$. Each finite prefix costs $O(t)$. For the auxiliary shapes the two ranges at $j=\log t+\sqrt{\log t}$ have upper coefficients $K$ and $2^d$. The second moment estimate for the ordinary part and the rare-cell estimate give uniform finiteness at each fixed height, with the corners negligible for all sufficiently late $j$ at that height.

For a fixed sufficiently large $c_0$ the corner test of Theorem~\ref{negativeendpoint} gives
\[
 A_j(t)\ge tL_j\quad(t\ge e^{j+c_0}),\qquad
 L_j=\frac{2^d(1-2\eps_j)^d}{|R_j|}\sim K\ell(e^j).
\]
In fact a test cube of volume $(1+\eta)|R_j|/t$, $0<\eta<1$, has side less than $\eps_j/2$ since $B_j|R_j|\to1$ and $\eps_j^d=e^{-j}/B_j$. Translations placing it inside a corner permit horizontal motion through an interval longer than $\eps_j/2$. The $\eps_j/10$-dense private mask then covers the interior range of length $1-2\eps_j$ in that coordinate. In the other coordinates the private part fills the full side. Taking all corners gives $2^d$ disjoint output cubes of side $1-2\eps_j$ up to boundaries. Let $\eta\downarrow0$ at this fixed $j,t$.

\smallskip\noindent\emph{Choice of the common function.}
For $j\ge j_0$ set
\[
 I_j=[e^{j+c_0},e^{j+c_0+1}),\qquad
 a_j=\frac1j+\max\left\{1,\sup_{t\in I_j}\frac{M(t)}{tL_j}\right\}.
\]
All these numbers are finite by monotonicity and \eqref{unif19}. Since $\ell(t)/\ell(e^j)\to1$ uniformly on $I_j$ and $2^d\le K$, we have $a_j>1$ and $a_j\to1$, including when $K=2^d$. Choose $a_0>1$ so large that $a_0 t\ge M(t)$ for $1<t<e^{j_0+c_0}$. Define
\[
               \Phi(t)=\sup_j A_j(a_j t)\quad(t>1),
               \qquad \Phi(t)=t\quad(0\le t\le1),
\]
where the supremum includes $j=0$. This definition uses only the unmodified single-size constants. With $a_*=\sup_j a_j<\infty$, we have $\Phi(t)\le A(a_* t)$. On $I_j$ we have $A_j(a_jt)\ge a_jtL_j\ge M(t)$, and $A_0(a_0t)$ handles the initial interval. Thus $\Phi\ge M$ everywhere above one. The same lower estimate yields normalized lower limit $K$. For each $\xi>0$, after a finite prefix of cost $O_\xi(t)$ the supremum is bounded by $A((1+\xi)t)$. Equation \eqref{unif19} and then $\xi\downarrow0$ give $\Phi(t)\sim Kt\ell(t)$.

\smallskip\noindent\emph{Finite stages and their sizes.}
Enumerate the following stages by $s\ge1$, using each entry once.
\begin{itemize}
\item For every $j$, including zero, and every $m\ge1$, use the finite family $\mathcal V_{j,m}$ just constructed from $R_j,a_j$. These stages will be common to all bases. Write $b_{j,m}$ for the corresponding maximum volume ratio.
\item Use each main stage $D$.
\item Reserve infinitely many separate stages, each consisting of the unit cube alone. These will be optional in Corollary~\ref{many19}.
\end{itemize}
Write $\mathcal R_s$ for the family at $s$ and $\delta_s>0$ for the shortest side in its finite box descriptions, including the full parent in each common stage. Choose $0<q_s\le2^{-s}/(16\sqrt d)$ so small that
\[
 (1+2q_s)^d\le
 \begin{cases}
 a_j/b_{j,m} &\text{at a common stage},\\
 1+D^{-1} &\text{at a main stage},\\
 a_0 &\text{at an optional cube}.
 \end{cases}
\]
All right sides are strictly greater than one. By construction,
\[
                (1+2q_s)^d C_{\mathcal R_s}(t)\le\Phi(t)
                \qquad(s\ge1,\ t>1).
\]
The optional case uses $A_0(t)\le A_0(a_0t)/a_0$. No additional continuum of cube sizes is used.

An occurrence $(s,u)$ supplies every translate of $uR$, $R\in\mathcal R_s$. Choose a countable list of occurrences, all sizes distinct, satisfying
\begin{equation*}\tag{5.c}\label{gap19}
 (s,u),(r,v)\text{ in the list},\quad v<u
             \quad\Longrightarrow\quad v<q_s u\delta_s .
\end{equation*}
Every finite sublist will have both arbitrarily small and arbitrarily large common rescalings in the list, retaining the stage indices.

Here are precise choices. Start with the empty list. At round $n$ insert $(n,\lambda_n)$, where $\lambda_n$ is the reciprocal of an integer, below all previous sizes, so small that \eqref{gap19} holds and $\lambda_n<\min(2^{-n},1/(8\sqrt d))$. Call the resulting finite list $\mathcal F_n$. Retain it and append two copies
\[
 \{(s,\tau_n u):(s,u)\in\mathcal F_n\},\qquad
 \{(s,\Lambda_n u):(s,u)\in\mathcal F_n\}.
\]
Take $0<\tau_n<2^{-n}$ so small that all sizes of the first copy are below the old minimum and below $\min(2^{-n},1/(8\sqrt d))$, satisfying \eqref{gap19} against all of $\mathcal F_n$. Take $\Lambda_n>2^n$ so large that the second copy is above both lists, satisfies \eqref{gap19} against them and has $\Lambda_nu\delta_s>2^n$ for every copied occurrence. Each choice imposes only finitely many strict inequalities. Within a copy distinctness and \eqref{gap19} hold by common rescaling. Every finite list of occurrences is eventually in all $\mathcal F_n$, proving the rescaling assertion. Call the occurrences of size above one large. Every member from such an occurrence created in round $n$ has diameter greater than $2^n$. All other sizes give diameter below $1/8$, since the prototypes lie in the unit cube. Only finitely many large occurrences can supply members below any fixed finite diameter cutoff.

\smallskip\noindent\emph{An upper bound with no loss.}
Include temporarily all occurrences. For a finite list active on $E$ process its sizes in decreasing order. At a given size retain every member disjoint from the union retained at strictly larger sizes. Let $U_{s,u}$ be the union retained at $(s,u)$. These unions are disjoint across occurrences. If a member of size $v$ was skipped on meeting $U_{s,u}$, it lies in the $q_su\delta_s$ neighborhood of that union in the maximum norm. Indeed its coordinate spans are at most $v$, and \eqref{gap19} applies.

Enlarging $U_{s,u}$ by this radius multiplies its volume by at most $(1+2q_s)^d$. In one coordinate, every nonempty component of a line section has length at least $u\delta_s$. Enlarging in that coordinate therefore costs at most $1+2q_s$ by integration. The box descriptions retain their lower side bounds in the other coordinates, so iteration proves the assertion. Consequently the full union $U$ satisfies
\[
 \begin{split}
 |U|&\le\sum_{s,u}(1+2q_s)^d|U_{s,u}|\\
 &\le\sum_{s,u}(1+2q_s)^d C_{\mathcal R_s}(t)|E\cap U_{s,u}|
 \le \Phi(t)|E|.
 \end{split}
\]
The input in each single-size estimate may be restricted to its retained union. Only finitely many sizes were ordered. Open-set exhaustion proves the upper bound for the whole family, hence for any subfamily and any diameter restriction.

\smallskip\noindent\emph{The matching lower bound.}
Let $\B_0$ consist of all common occurrences. Let $\B_+$ add to $\B_0$ just the large main occurrences, and let $\B_-$ add to $\B_0$ all main occurrences. For now omit the optional cubes. Both $\B_0$ and $\B_-$ are recurrent. Indeed a finite list can be rescaled using the first copy of $\mathcal F_n$, scaling its translation vectors by the same factor. The second copy similarly takes every finite list in $\B_-$ to arbitrarily large diameters in $\B_+$.

Fix $j,m,t,\rho$. An occurrence of $\mathcal V_{j,m}$ in $\B_0$ can be taken so small that all its members have diameter below $\rho$, or so large that all have diameter above $\rho$, since the family is finite. Scaling the input as well shows that each restricted constant is at least $C_{\mathcal V_{j,m}}(t)$. Taking the supremum first in $m$ and then in $j$ gives $\Phi(t)$ for each restriction. Together with the upper bound this proves \eqref{exacteq}, even for every intermediate choice of occurrences containing $\B_0$. The non-strict versions follow by inclusion. The argument works with a single choice of sizes for all $t,\rho$. Finiteness gives density as in Appendix~\ref{dual}, and the common cube stages supply arbitrarily small cubes through every point.

\smallskip\noindent\emph{Positive differentiation.}
Write $w(h)=h\ell(h)$ for $h\ge0$, with $w(0)=0$. We have $\Phi\asymp w$ globally, by the equivalent at infinity, the lower bound $\Phi(t)\ge t$ and finiteness on bounded intervals. We prove the global estimate
\[
        |\{M_{\B_0} h>1\}|\lesssim_{d,K,a_*}\int w(|h|)
\]
also with any of the optional cubes. Each common member is contained in its full parent at the same size, and its average of $|h|$ is at most $a_*$ times the parent average. It suffices to treat full parents at threshold $1/a_*$. Cube parents and optional cubes are covered by the ordinary cube inequality.

For clarity we prove the private estimate for arbitrary lists of translates of one auxiliary parent at one size. Set $\eta=1/(2a_*)$. In normalized coordinates write $P_j=X\times(0,1)^{d-1}$ for the private part of $R_j$. Suppose $\int_{u_i+P_j}|h|>\eta |R_j|$ for each parent $u_i+R_j$. Let $V$ be their union and assign every point of $V$ to its first covering parent. With $w_i$ the assigned volumes put
\[
 Z=\sum_i \frac{w_i}{|R_j|}\ind_{u_i+P_j}.
\]
Then $\int_V |h|Z\ge\eta|V|$. For every integer $p\ge2$,
\[
          \int Z^p\le |V|\left(\frac{C_d p}{\log(e+p)}\right)^p .
\]
For $p\le B_j^2$ this follows from Lemma~\ref{ordinary18} with the auxiliary sweep bound of Section~\ref{optimaltrans}. The constant is uniform because $B_j|R_j|\asymp1$ and $B_j\eps_j\le1$ after increasing $j_0$. For orders $2\le p\le B_j^2$ below the fixed threshold for the asymptotic estimate, use the moment expansion of Lemma~\ref{ordinary18} at exponential parameter one. The factor after summing the distinguished indices is $O_{p,d}(|V|)$, uniformly in the stage. For $p>B_j^2$ use $\int Z\le|V|$ and $Z\le2^d/|R_j|\lesssim_d B_j$. Indeed all parents whose private parts contain a given point lie in the cube of side two centered there, and their assigned pieces are disjoint.

To see the modular consequence directly, split $V$ into $|h|<1$ and $e^{n-1}\le |h|<e^n$ for integers $n\ge1$, indexing the first set by $n=0$. Put $p_n=2n+2$ and $T_n=T p_n/\log(e+p_n)$. The sum of the contributions to $\int_V |h|Z$ from $Z>T_n$ on the respective sets is at most
\[
  \sum_{n\ge0}e^n T_n^{1-p_n}\int Z^{p_n}
       \le |V|\sum_{n\ge0} e^n T_n(C_d/T)^{p_n}
       \le \tfrac12\eta |V|
\]
for sufficiently large $T=T(d,\eta)$, by geometric summation. On the remainder $Z\le T_n\lesssim T\ell(|h|)$. Thus $|V|\lesssim_{d,\eta}\int_V w(|h|)$. This estimate is preserved by a common scaling. Across occurrences retain disjoint full unions as above, using the same $\delta_s$, and sum their integral bounds. The enlargement factors are bounded uniformly, so repetitions incur no additional factor.

The corner cubes have relative volume at most $C_d e^{-j}$. The part with $|h|\le \eta e^j/(2C_d)$ contributes at most $\eta/2$ to the full average. Above this cutoff $B_j\lesssim_{d,K,\eta}\ell(|h|)$. Since $|R_j|^{-1}\lesssim B_j$, a corner contribution above $\eta$ forces the average of $w(|h|)$ over the enclosing cube to exceed a fixed positive constant. The ordinary cube inequality covers all repetitions at once. This proves the displayed estimate.

At each finite upper cutoff $\rho$, only finitely many large main occurrences need be added for $\B_+$. Each has a linear bound by comparison with cubes. Thus the same estimate holds there with a constant depending also on $\rho$. Applying it to $|h|\ind_{\{|h|>M\}}/\theta$ for fixed $\theta>0$ gives an exceptional measure tending to zero for native $h$, since $w(s/\theta)\lesssim_\theta w(s)$. Bounded truncations differentiate by density, proving positivity of both bases.

\smallskip\noindent\emph{Divergence.}
For every main depth $D$ the fresh size $\lambda_n$ for its stage is reciprocal to an integer. In the normalized unit cube the input at the end of the proof of Theorem~\ref{sharpcoefficient} has $w$-integral $O(1)$ and average at least $c\sqrt D$ on every label, which together cover the cube apart from grid faces. Tile $[0,1]^d$ at this size and repeat the rescaled input in each tile. The integral bound is unchanged. Choose depths $D(q)$ so large that the witnessing diameters are below $1/q$ and the multipliers $2q/(c\sqrt{D(q)})$ are at most $2^{-q}$. Since $w(\alpha h)\le\alpha w(h)$ for $0\le\alpha\le1$, the supremum of the multiplied inputs has finite $w$-integral. Their averages exceed $q$ away from the countable union of the omitted faces. For each $q$ cover that null set by an open $O_q\subset(-1,2)^d$ with $w(q)|O_q|<2^{-q}$ and include $q\ind_{O_q}$ in the supremum. Arbitrarily small common cubes give divergence on the faces. Redefine infinite values on a null set. This gives the stated compactly supported witness for $\B_-$.
\end{proof}

\begin{corollary}[One exact halo and many analytical classes]\label{many19}
For the single function $\Phi$ of \eqref{exacteq} there are $\cc$ analytically inequivalent translation-invariant bases of each sign satisfying all the cutoff identities. Each class admits $2^\cc$ representations. The bases can be chosen with
\[
 \en_{\B_+}(a)=\en_{\B_-}(a)=\infty,\qquad
 L_{\B_+}=0,\quad L_{\B_-}=\infty\qquad(a>0).
\]
More precisely, for each $0<\rho<\infty$,
\[
 \lim_{a\downarrow0}\en_{\B_+}(a,\rho)=0,\qquad
 \en_{\B_-}(a,\rho)=\infty\quad(a>0).
\]
There are also $\cc$ further positive classes satisfying \eqref{exacteq} with recurrent representatives $\B_0$ for which $\en_{\B_0}(a)\to0$ as $a\downarrow0$. The negative representatives $\B_-$ can be taken recurrent.
\end{corollary}
\begin{proof}
For any subset $J$ of the optional stage indices add all occurrences of those indices to each of the three bases. Keep the notation $\B_0,\B_+,\B_-$ for this triple. The estimates and the witnesses above persist, as do the two recurrence assertions and the transfer of finite lists from $\B_-$ to $\B_+$ at large diameters.

\smallskip\noindent\emph{The energies.}
Fix $a,\rho>0$. Take all tiled main labels at the fresh size for depth $D$, with $D$ sufficiently large for the diameter bound. Their union has measure one. The unmultiplied tiled input, restricted to this union, has normalized $\Phi$-cost at most a constant $C$ independent of $D$ and minimum average at least $c\sqrt D$. By \eqref{identity},
\[
           \en_{\B_-}(a,\rho)\ge c\sqrt D-C/a .
\]
Letting $D\to\infty$ gives $\en_{\B_-}(a,\rho)=\infty$ and thus $L_{\B_-}=\infty$. A common enlargement preserves all normalized incidence atom measures and the ratios $|U|/|R_i|$. Since the cost uses the same $\Phi$, it preserves $e_\F(a)$ in \eqref{energy} exactly. Every finite list in $\B_-$ has such an image in $\B_+$ by using one sufficiently large second copy of a list $\mathcal F_n$ containing the relevant occurrences. Thus $\en_{\B_+}(a)=\infty$ for all $a>0$.

For the positive bases take a list below the cutoff $\rho$, with union $U$, and a nonnegative simple function $h$ supported on $U$. Write $m=\min_i\av_{R_i}h$. If $m\ge\theta>0$, the modular estimate above gives
\[
       |U|\le C_\rho\int_U w(2h/m)
                 \le \frac{C_{\rho,\theta}}{m}\int_U\Phi(h).
\]
Indeed the maximal function of $2h/m$ exceeds one throughout $U$, and $\ell(2z/m)\lesssim_\theta\ell(z)$. For $a\le1/C_{\rho,\theta}$ the payoff in \eqref{identity} is then nonpositive. If $m<\theta$ it is below $\theta$. Lemma~\ref{finite} gives $\en(a,\rho)\le\theta$. For $\B_0$ this is uniform even without a cutoff. This proves the remaining limits, and in particular $L_{\B_+}=0$. Recurrence would preserve unrestricted energy below every cutoff, so $\B_+$ is not recurrent.

\smallskip\noindent\emph{Distinguishing the operators.}
If two choices differ at optional index $s$, take $v=\lambda_s$ and use
\[
 E=(0,v/8)^d,\qquad x=(3v/4,\ldots,3v/4),\qquad \rho=2\sqrt d\,v .
\]
With the optional cube $(0,v)^d$ present, the upper extremum of averages of $\ind_E$ at $x$ below $\rho$ is at least $8^{-d}$. With it absent there is no occurrence of size $v$. Every smaller member has diameter below $\sqrt d\,q_s v\delta_s<v/2$ and cannot meet $E$ from $x$. Every larger occurrence $(r,u)$ has minimum diameter at least $u\delta_r>v/q_r>\rho$. For the choice omitting $s$, the upper extremum at $x$ is therefore zero. This gives $\cc$ distinct classes within each of the three families. The two positive groups are disjoint also by their unrestricted energies, since analytic equivalence gives the same unrestricted maximal estimates and the preceding payoff bound then applies. For the matching upper bound, fix an open rational box $I$, an integer $N\ge1$ and a rational $r>0$. Among the members containing $I$, contained in $(-N,N)^d$ and of diameter below $r$, choose a countable collection whose indicators are dense in $L^1$ among those of the eligible members. Such a collection exists by separability. For any $x\in R$ with $\diam R<\rho$, choose $I\ni x$ inside $R$, an enclosing cube and $\diam R<r<\rho$. Approximation within this triple preserves eligibility and gives convergence of the signed averages by absolute continuity of the integral on the enclosing cube. Thus the countable union of these collections determines the extrema. There are at most $\cc^{\aleph_0}=\cc$ such records since open sets have a countable base.

\smallskip\noindent\emph{Representations.}
Replace each member by the interior of its closure. For finite box unions this adds only a null set of faces and preserves the diameter. The result is again a finite union of open boxes. Indeed, subdivide at all coordinate endpoints. At any interior point take the open grid interval in each coordinate, joining the two adjacent intervals across their common endpoint when the point lies on a grid hyperplane. The resulting product lies in the interior, and only finitely many products occur. An added observation point can be reached by translating the original member by vectors tending to zero, so all signed extrema are preserved, including under either diameter restriction. Fix one common stage containing the unit cube. Choose any $Y\subset(0,1)^d$. At every occurrence of this stage of size $u$, adjoin all translates of $u((0,1)^d\setminus\{y\})$ for $y\in Y$. The same normalized punctures are used at all copies. Tag each punctured member by its cube occurrence before rescaling a finite list. Completion commutes with scaling and the tagged puncture is present at the image occurrence, so recurrence is preserved whenever asserted. Each punctured cube is a finite union of open boxes. The punctured orbits are absent from the canonical family. At a fixed size their translation orbits are pairwise distinct. Equality after translation first identifies the closed bounding cubes, then the relative positions of the missing points. They preserve the extrema, and in both operations finite lists correspond up to null changes in both directions. Thus all the energy statements persist. There are $2^\cc$ choices, the upper bound for families of open sets.
\end{proof}

The equality in \eqref{exacteq} is an equality of suprema over indicator inputs. The optional cubes show that the pointwise maximal operators can differ below a fixed cutoff. The two diameter restrictions here are imposed separately. Indeed, for a fresh main occurrence of side $v=\lambda_s$ the band $(v\delta_s/2,2\sqrt d\,v)$ contains the full occurrence and no other size by \eqref{gap19}. In that band $\B_-$ has halo at least $t$ while $\B_0$ and $\B_+$ have zero halo. The next section gives a different construction for simultaneous restrictions. Full dilation invariance already fails by \eqref{gap19}. Between the diameters of members from smaller occurrences and the minimum diameter at the chosen occurrence there is a nonempty open gap.

\section{Simultaneous diameter cutoffs at the sharp coefficient}\label{bands}

For any $I\subset(0,\infty)$ let $M_{\B,I}$ use precisely the members with diameter in $I$, taking the empty supremum of nonnegative averages to be zero. Write $\Phi_{\B,I}$ for its indicator constant. The strict superlevel sets are open, without a measurability requirement on $I$. In particular, $I$ may be an interval with either endpoint included or excluded, or a singleton.

\begin{theorem}[Coincidence for arbitrary diameter restrictions]\label{bandmain}
In every $\R^d$, $d\ge1$, there are translation-invariant Busemann--Feller density bases of finite unions of open axis-parallel boxes
$\B_0\subset\B_+\subset\B_-$ with the following properties.
\begin{enumerate}
\item For every $I\subset(0,\infty)$, every measurable set $E$ and every point $x$,
\begin{equation*}\tag{6.a}\label{bandidentity}
 M_{\B_0,I}\ind_E(x)=M_{\B_+,I}\ind_E(x)=M_{\B_-,I}\ind_E(x).
\end{equation*}
Consequently their halo functions agree at every $t>1$ for that restriction. For \emph{every nonempty} $I$ the common function satisfies
\[
          \Phi_I(t)\sim 2^d t\ell(t)
               \sim 2^d\,\frac{t\log t}{\log\log t}
               \qquad(t\longrightarrow\infty).
\]
For the one-sided cutoffs the exact global identities \eqref{exacteq} hold as well.
\item The bases $\B_0,\B_+$ differentiate the common native class. For $\B_-$ a nonnegative compactly supported function in the class has infinite upper derivative everywhere on $[0,1]^d$. Both $\B_0$ and $\B_-$ are recurrent.
\item The energy conclusions of Corollary~\ref{many19} hold. There are $\cc$ analytically inequivalent choices in each of the three groups, all sharing the entire collection of indicator operators in \eqref{bandidentity}. Each class has $2^\cc$ representations.
\end{enumerate}
\end{theorem}

There are two separate issues. First, for each main region we need a family of subsets that can reproduce its indicator tests at exactly the same diameter while controlling averages of general functions. Second, the sharp equivalent must still hold inside arbitrarily thin bands. To this end we include additional ordinary masks at many overlapping sizes. The proof below estimates them together with the ordinary parts of the main regions. All size choices precede the choice of $I$, $E$ and $t$.

\subsection{Subsets that preserve the diameter}

Use the modified main stages of Section~\ref{optimaltrans}. At depth $D$ write $v=(i,r)$ for a label, $R_v=G_{ir}\times(0,1)^{d-1}$, $r_v=|R_v|\asymp b_i$ and $P_v$ for the ordinary part. Put
\[
 C_{vj}=R_v\cap(E_j\times(0,1)^{d-1}),\quad
 T_j=\exp(J^{16}X_j),\qquad c_j=(10JT_j)^{-1}.
\]
The ordinary and rare parts partition $R_v$. Uniformly for all sufficiently large $D$ we have
\begin{equation*}\tag{6.b}\label{bandcaps}
 |P_v|>(1-1/(4D))r_v,\qquad
 \sum_{l>j}|C_{vl}|<c_jr_v/(8D)\quad(1\le j\le J).
\end{equation*}
Indeed $|C_{vl}|\le 2e^{-X_l}$, $r_v\gtrsim B^{-1}$, $\log B\le 6\log X_1$ and $X_{j+1}=J^{32}X_j$. The total rare measure divided by $r_v$ is at most $O(BJ e^{-X_1})$.

For each $v$ include all sets $S=R_v\cap O$, with $O$ a finite union of bounded rational open boxes, satisfying
\begin{equation*}\tag{6.c}\label{bandvariants}
 \begin{gathered}
   \diam S=\diam R_v,\qquad |S|>(1-1/D)r_v,\\
   \text{for some } k\in\{1,\ldots,J\},\qquad
                |S\cap C_{vj}|<c_jr_v\quad(j\ne k).
 \end{gathered}
\end{equation*}
We call $k$ a distinguished column of $S$. The allowed family is countable. The number of boxes in an individual description is finite but need not be uniformly bounded.

\begin{lemma}[Recovery of every indicator test]\label{bandrecover}
If $x\in R_v$ and $|E\cap R_v|>r_v/t$, $t>1$, some $S$ in \eqref{bandvariants} contains $x$ and has $|E\cap S|>|S|/t$.
\end{lemma}
\begin{proof}
Write $z=|E\cap R_v|/r_v$ and take the first $k$ with $z>c_k/2$, or $J$ if there is no such index. Earlier rare parts meet $E$ in at most $c_jr_v/2$ each. The total discarded mass from later parts is below $zr_v/(4D)$ by \eqref{bandcaps} if $k<J$, and zero otherwise.

Let $b=1-1/(2D)$. From $P_v\cup C_{vk}\cup\bigcup_{j<k}(E\cap C_{vj})$ select a measurable subset of volume $br_v$ maximizing its intersection with $E$. This is possible by nonatomicity and $|P_v|>br_v$. The captured volume is at least
\[
          r_v\min\{b,(1-1/(4D))z\}>br_v/t.
\]
This also covers $z=1$. Approximation in measure by $R_v\cap O$ preserves all strict inequalities, including every volume cap. To enforce the diameter, take two points of $\overline{R_v}$ at its diameter. Adjoin to $O$ rational open boxes containing these points and $x$, with total volume sufficiently small to keep the strict inequalities. The closure of the resulting intersection contains both extremal points and the intersection contains $x$. This proves the claim.
\end{proof}

\subsection{A uniform estimate for the selected rare parts}

We use the elementary implication of the height decomposition in Section~\ref{coincidence}. Put $F_p=p/\log(e+p)$ and $w(s)=s\ell(s)$. If $Z\ge0$ satisfies
$\int Z^p\le W(C F_p)^p$ for all integers $p\ge2$, then for every $\epsilon>0$ and $h\ge0$,
\begin{equation*}\tag{6.d}\label{bandmod}
                   \int h Z\le\epsilon W+C_{C,\epsilon}\int w(h).
\end{equation*}
Indeed use $p=2n+2$ on the height ranges with upper endpoints $e^n$, starting with $h<1$, and sum the bounds above $T F_p$ as there. The same $Z$ must work at every order.

\begin{lemma}[A bound uniform in the choice of subsets]\label{bandrare}
For any finite list of translates of the subsets \eqref{bandvariants} at one fixed main occurrence (one grid, depth and size), let $V$ be the union of the corresponding \emph{full} parents. If on each subset the integral of $h\ge0$ over its rare part exceeds one quarter of the parent volume, then
\[
                        |V|\lesssim_d\int_V w(h).
\]
\end{lemma}
\begin{proof}
Fix one parent and one witnessing $k$ per entry. Normalize the size to one. Work first in one unit translation block, translated so the origins lie in $[0,1)^d$. Denote the full union in the block by $V'$ and restrict $h$ to $V'$. In columns $j\ne k$ the contribution from $h\le T_j$ is at most $\sum_j T_jc_jr_v=r_v/10$. Enlarge the surviving parts to their full cells, keeping the condition $h>T_j$ in columns $j\ne k$.

Round the first translation coordinate to one of the two adjacent lattice shifts of mesh $1/m$ and extend the transverse factor to $(0,2)^{d-1}$. Before rounding, more than $(1/4-1/10)r_v=3r_v/20$ remains. The two translates cover those cells up to null sets with the same column labels. At the physical integration point the test $h>T_j$ is unchanged. Thus at least one shift gives integral $>3r_v/40\gtrsim b_i$. Retain one copy for each pair of rounded offset and label, with its own $k$. Stop at the first prefix with weight at least one, or keep all pairs if their weight is smaller. The resulting weight $W$ satisfies $0<W\le2$ for a nonempty list, with at most $2B$ pairs, and $|V'|\lesssim_d W$. Indeed before stopping, all parents giving the same pair lie in a one-mesh enlargement of the same horizontal grid set times the transverse double cube. After stopping at weight one use $|V'|\le2^d$. All retained integral bounds still refer to the input on $V'$.

At an offset $a$ let $A_i^a$ be the retained indices at level $i$ and put $w_a=\sum_i b_i|A_i^a|$. If every $|A_i^a|\le M_i/J^8$, use Lemma~\ref{prune17} simultaneously in all columns. At each other offset partition the labels by their chosen $k$ and apply the one-column assertion of that lemma to each group separately at its $k$. At least $3W/4$ survives. We keep $w_a,W$ at their values before pruning. Each offset of the second kind costs more than $1/(DJ^8)$, so there are at most $2DJ^8$ of them.

Let $Z$ count all rare memberships after this selection at the first kind of offset, and only the distinguished memberships at the second kind. Extend the count across the transverse double cube. At any one offset a symbol of type $j$ contributes at most $34W_j$. For the second kind only the one group $k=j$ can contribute. The additional memberships with $j\ne k$ at the second kind are counted only where $h>T_j$. At one offset a type $j$ carries at most $D W_j$ labels before any pruning, so the additional count $Z_0$ satisfies
\[
 Z_0\le 2D^2J^8\max_{j:\,h>T_j} W_j\lesssim\ell(h)
\]
with empty maximum zero. Here $\ell(T_j)\gtrsim J^{16}X_j/\log X_j$ and $W_j\le X_j/(\sqrt D\log X_j)$. Consequently
\[
                c_d W\le\int h Z+C_d\int_{V'} w(h).
\]

For completeness, use the finite product weights in \eqref{site17} to estimate $Z$. At order $2\le p\le B^2$ set $\theta=\log(e+p)/1000$. Let $Z_a$ be the contribution to $Z$ at offset $a$, with all its labels reading the same symbol. At each nonempty offset the weighted mean of $e^{\theta Z_a}-1$ in that model is at most
$\sum_j e^{-X_j/2}\le B^{-1}\le w_a$, since $34\theta W_j\le 0.204X_j/\sqrt D<X_j/2$. Multiplying the bounds $1+w_a$ and subtracting one gives at most $We^W$. The padded array in \eqref{site17} dominates the zero-extended count. Apply the comparison to the exponential excess at the at most $2B$ distinct offsets and integrate over the transverse double cube. Thus
\[
              \int Z^p\lesssim_d W p!\theta^{-p}.
\]
For $p>B^2$ use $Z\le2B$, $\int Z\lesssim_d W$ by summing the pair volumes, and $2B\lesssim p/\log(e+p)$. These give the hypotheses of \eqref{bandmod} with a uniform constant. Taking $\epsilon<c_d/2$ proves the block estimate. The enclosing double cubes have multiplicity at most $2^d$ almost everywhere, so summing proves the lemma. All selections were made before fixing $p$.
\end{proof}

\subsection{Ordinary parts at overlapping sizes}

Here is a version of Lemma~\ref{ordinary18} for many sizes. We specify the grid property used in the argument, then verify its availability. A stage has a physical side $u$, parents of the form
\[
 R_v=G_v\times(0,u)^{d-1}\subset(0,u)^d,\qquad r_v=|R_v|,
\]
and ordinary parts $P_v$ of the same form, with horizontal factors contained in $G_v$. The horizontal factors are unions of open cells of length $\Delta=u/m$. At most one ordinary label occurs in each cell. We use $r_v$ here in physical units. There are absolute bounds, uniform over the stages,
\[
          r_v/u^d\gtrsim B^{-1},\qquad q_v\lesssim r_v/u^d ,
\]
where $B\ge2$ is integral and $q_v$ are the finite model weights of the ordinary labels, of sum at most one.

Each stage has dyadic lengths $h_*=\Delta/L<\Delta\le H\le u$, where $L\ge2$ is a power of two and $\Delta,H$ are powers of two with integral exponents. The intervals $[h_*,H]$ are pairwise disjoint across stages. All dyadic intervals use the grid anchored at zero. Cell bounds are understood almost everywhere. No separation of the physical sides $u$ is required. Put $M=H/\Delta$. Extend the ordinary cell indicators $I_v$ by zero outside $0,\ldots,m-1$. Require that for every interval of $M$ consecutive integers and any $1\le k\le B^2$,
\begin{equation*}\tag{6.e}\label{bandlocal}
      \frac1M\sum_{z=z_0}^{z_0+M-1}\prod_{j=1}^k I_{v_j}(z-a_j)
              \le C\prod_{a\ {\rm distinct}}q_{v(a)}.
\end{equation*}
Here the $a_j$ are integers, $v(a)$ is the label requested at $a$ and a conflict at one offset makes both sides zero. This compares a cell average with the product model using one symbol per distinct offset.

\begin{lemma}[A joint ordinary estimate]\label{bandordinary}
Consider any finite list of translates of these parents of union volume $W$. The following estimates are uniform over the finite list and the stages satisfying the conditions above.
\begin{enumerate}
\item If the ordinary integral of $f\ge0$ exceeds $\eta r_v$ at every member, $\eta>0$, then $W\lesssim_{d,\eta}\int w(f)$, with dependence also on the uniform constants.
\item Suppose $L\ge L_0$ at all stages in the list. If every ordinary part has integral of $\ind_E$ above $r_v/s$, then as $s\to\infty$,
\[
   W\le (A+o(1))s\ell(s)|E|,\qquad
                  A=2^{d-1}(2+1/L_0).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Assign the union disjointly to its first covering members, with volumes $w_i$. Write $Q_i=y_i+(0,u_i)^d$ for the enclosing cube, $\beta_i=w_i/u_i^d$, and $\gamma_i=w_i/r_{v_i}$. For a concentric dilation of $Q_i$ use the notation $cQ_i$.

\smallskip\noindent\emph{Removing a small weight.}
Process the list in decreasing order of side, breaking ties arbitrarily. Discard $i$ if at some point of $3Q_i$ the sum $\sum_{j\ {\rm previously\ kept}}\beta_j\ind_{3Q_j}$ exceeds $T$. Open cubes may be replaced by their closures in this test. For every such $j$ contributing at that point, $Q_i\subset9Q_j$. Hence all discarded assigned pieces lie in
$\{\sum_j\beta_j\ind_{9Q_j}>T\}$, up to boundaries. Their total volume is at most $9^d W/T$. For the remaining indices
\[
            \sum_{i\ {\rm kept}}\beta_i\ind_{3Q_i}\le T+1
\]
by considering the last contributing index at each point and using $\beta_i\le1$. In the following sums use only the kept indices. For the first assertion take $L_0=2$ in the definition of $A$. Set
\[
              Z=\sum_i\gamma_i\ind_{y_i+P_{v_i}}.
\]
We have $\int Z\le W$. The lower bound on the tested integral against $Z$ uses the retained weight at least $(1-9^d/T)W$.

\smallskip\noindent\emph{An upper function on each fine grid.}
Fix a transverse point $x'$ and in a stage use just those indices whose transverse cubes contain $x'$. Write $x_1=\Delta(z+y)$ with $z\in\mathbb Z$ and $0<y<1$. Split the phase $y$ into $L$ equal bins. In each bin replace the horizontal indicator of member $i$ by
\[
             \sum_{a} I_{v_i}(z-a),
\]
where $a$ ranges over the at most two values of $\lceil y_{i,1}/\Delta-y\rceil$ in the interior of that bin. Indeed $\lfloor z+y-y_{i,1}/\Delta\rfloor=z-\lceil y_{i,1}/\Delta-y\rceil$, so the sum dominates off grid faces. Multiply by $\gamma_i$ and sum in this stage to obtain $Y$. It is constant horizontally on cells of length $h_*$. On each dyadic horizontal interval of length $H$ put
\[
       P=\sum_i\beta_i ,
\]
including only the indices in this stage allowed by $x'$ whose enclosing horizontal intervals meet the $H$-interval, using closures. Use just these indices in defining $Y$ there. This restriction keeps the upper bound on the actual sum because an omitted cube cannot contain a tested point in the interval. In particular the functions $P$ are supported in the corresponding enlarged cubes, and over any subcollection of stages
\begin{equation*}\tag{6.f}\label{bandbudget}
           \sum P\le T+1,\qquad \int\sum P\le 3^d W .
\end{equation*}
These assertions follow term by term since $H\le u$. A point in a counted interval is at horizontal distance at most $H$ from the enclosing horizontal side, and its transverse coordinate belongs to the transverse cube. Thus the contribution to $P$ is bounded by $\beta_i\ind_{3Q_i}$ almost everywhere.

\smallskip\noindent\emph{Exponential estimate on one coarse interval.}
For an integer $p\ge2$ write $D_p(z)=\sum_{k=0}^p z^k/k!$. If $p\le B^2$ at this stage, $\theta>0$, then on every such interval
\begin{equation*}\tag{6.g}\label{bandcomp}
       \av_H D_p(\theta Y)\le \exp(\lambda P),
                 \qquad \lambda=C_1 e^{A\theta}.
\end{equation*}
Here $\av_H$ averages in $x_1$ only. For a fixed bin, $z$ runs over $M$ consecutive cells. Expand the nonconstant terms and apply \eqref{bandlocal} to every monomial. In the product model, at a given offset $a$ only one ordinary label can contribute. All translations contributing to that label and offset have horizontal origins in an interval of length at most $(1+1/L)\Delta$ and transverse origins in $x'-(0,u)^{d-1}$. Their original disjoint assigned pieces lie in the swept union of the full parent. Each horizontal grid cell sweeps length at most $(2+1/L)\Delta$ and the transverse enclosure has volume $(2u)^{d-1}$. Dividing by $r_v$ bounds the contribution at the offset by $A$.

The sum of the model means is at most $2\sum_i\gamma_i q_{v_i}\lesssim P$. The factor two here is outside the bound $A$ on an individual offset. By the chord bound on $[0,A]$ and multiplication over offsets, the model exponential mean is at most $\exp(C_2 e^{A\theta}P)$. The comparison factor in \eqref{bandlocal} multiplies only the nonconstant terms. Using $1+C(e^z-1)\le e^{Cz}$ for $C\ge1$, $z\ge0$, and averaging the bins proves \eqref{bandcomp}.

\smallskip\noindent\emph{Combining the grids.}
For now use the stages with $B^2\ge p$, ordered from the coarsest interval $[h_*,H]$ to the finest. Denote their functions by $Y_n,P_n$. All previous functions are constant horizontally on the next $H$-interval by dyadic nesting and the ordering of the disjoint intervals. For
\[
              \mathcal H_n=D_p\left(\theta\sum_{j\le n}Y_j\right)
                         \exp\left(-\lambda\sum_{j\le n}P_j\right)
\]
we have $\av_H \mathcal H_n\le \mathcal H_{n-1}$ on each such interval by \eqref{bandcomp} and $D_p(a+b)\le D_p(a)D_p(b)$ for $a,b\ge0$. Integrate $\mathcal H_n-1$, which has bounded support, starting with $\mathcal H_0=1$. Writing $Y_*=\sum Y_n$, $P_*=\sum P_n$, this gives
\[
 \int (D_p(\theta Y_*)-1)e^{-\lambda P_*}
       \le\int(1-e^{-\lambda P_*})\le3^d\lambda W .
\]
Hence, by \eqref{bandbudget},
\begin{equation*}\tag{6.h}\label{bandmoment}
               \int Y_*^p\le 3^d W\lambda e^{\lambda(T+1)}p!\,\theta^{-p}.
\end{equation*}
For the remaining stages $B^2<p$ their actual sum in $Z$ is pointwise at most $C\sqrt p\,(T+1)$, since $\gamma_i\lesssim B\beta_i$. It has integral at most $W$, giving $L^p$ norm at most $(C\sqrt p\,(T+1))^{1-1/p}W^{1/p}$.

For the first assertion fix $T=2\cdot9^d$. With $\theta=\log(e+p)/(2A)$, \eqref{bandmoment} and the last bound give $\|Z\|_p\lesssim_d F_p W^{1/p}$ at every order for the same retained list. Since $\int fZ\ge\eta W/2$, apply \eqref{bandmod} with $\epsilon=\eta/4$.

For the second assertion choose $p=\lceil\log s\rceil$, $T=\log p$ and $\theta=(\log p-3\log\log p)/A$ for all sufficiently large $p$. Then $\lambda(T+1)=o(p)$, and $\sqrt p\,(T+1)=o(p/\log p)$. By Stirling's formula,
\[
        (1-o(1))W/s\le\int_E Z
        \le(1+o(1))\frac{A p}{e\log p}W^{1/p}|E|^{1-1/p}.
\]
For $W>0$ this yields
\[
 W\le (1+o(1))s\frac{A p}{e\log p}
                \left(s\frac{A p}{e\log p}\right)^{1/(p-1)}|E|.
\]
The last power tends to $e$ since $\log s=p+O(1)$. As $p/\log p\sim\ell(s)$ this gives the stated constant.
\end{proof}

\subsection{Realizing the grids and every diameter}

We describe two kinds of stages to which Lemma~\ref{bandordinary} applies. We will always choose $u$ to be a positive dyadic rational and may prescribe any sufficiently small dyadic $H$ before selecting the mesh. The phase subdivision $L$ may be any sufficiently large power of two. Choose $\Delta$ a sufficiently small power of two, so that $m=u/\Delta$ and $M=H/\Delta$ are integers.

\smallskip\noindent\emph{Local product comparisons.}
At a main stage use the symbols of Section~\ref{sharptranslation} with the modified parameters of Section~\ref{optimaltrans}, including \eqref{site17} through order $B^2$. At an auxiliary stage use just one ordinary label of weight $1/B$ and the empty symbol of weight $1-1/B$, with $B$ a large integer. In both cases impose \eqref{bandlocal} with $C=2$ at the same time. Here are details of the finite averaging argument.

Give the $m$ cells the product weights of the corresponding symbols. After subtracting $z_0$, only offsets between $-m$ and $M$ can contribute to a nonzero product. For a given list the weighted mean of its normalized sum is at most the product on the right of \eqref{bandlocal} before the factor $C$, by zero extension. A change of one symbol alters at most $B^2$ terms and hence the average by at most $B^2/M$. For fixed parameters the positive model products have a positive minimum independent of $m$. Therefore the total weight of failures with $C=2$ tends to zero, even after summing over the polynomially many lists. Indeed if a function of $m$ symbols changes by at most $b$ at each coordinate, successive averaging over the last coordinates expresses its deviation from its mean as a sum of $m$ increments of mean zero at each preceding prefix and absolute value at most $b$. The chord bound gives a mean exponential of each increment at parameter $\theta$ of at most $\cosh(\theta b)\le e^{\theta^2b^2/2}$ at every prefix. Iteration and optimization bound the weight of either specified deviation of size $a>0$ by $\exp(-a^2/(2mb^2))$. Here $M/m=H/u$ is fixed while $m$ increases. Zero products vanish identically. The frequency and global grid tests for the main stages have vanishing total failure weight by the same argument, including the extra sites used for \eqref{site17}.

\smallskip\noindent\emph{An interval of exact diameters from one auxiliary stage.}
Write $X\subset(0,1)$ for the union of winning open cells in normalized coordinates and take the full parent $u(X\times(0,1)^{d-1})$. Put $\sigma=B^{-2}$. In addition to $1/(2B)\le |X|\le2/B$, require
\[
 [1-2\sigma,1-\sigma]\subset X-X,\qquad
 [-1/4,1/4]\subset
 (X\cap(1/4,3/4))-(X\cap(1/4,3/4)).
\]
For the first inclusion require a pair of winning cells at every integer displacement from $1$ to $\lfloor(1-\sigma/2)m\rfloor$. For the second use cells wholly in the middle half and positive displacements up to $\lfloor m/3\rfloor$. For each displacement there are $\gtrsim_\sigma m$ candidate pairs. The mean count is their number divided by $B^2$, and one symbol changes at most two terms. The preceding bound allows all these requirements simultaneously for large $m$. Differences of open cells at displacement $l$ fill $((l-1)/m,(l+1)/m)$, and zero is supplied by one nonempty cell.

Include the full parent and every subregion
\[
          u\big((X\cap(a,b))\times(0,1)^{d-1}\big),
   \qquad a,b\in X,\quad b-a\in[1-2\sigma,1-\sigma].
\]
Each has at least $(1-4/B)$ times the parent volume since at most $2\sigma$ of horizontal length is removed. The endpoints belong to the closure of the truncated factor because $X$ is open. Thus these regions realize the entire interval of diameters
\begin{equation*}\tag{6.i}\label{bandspan}
    \left[u\sqrt{d-1+(1-2\sigma)^2},\
                         u\sqrt{d-1+(1-\sigma)^2}\right].
\end{equation*}
They contain the middle portion of the mask. Each such region $S$ satisfies
$|S-S|\gtrsim_d u^d$ and $|S|\le 2u^d/B$, including in dimension one.

For each integer $B$ sufficiently large choose finitely many positive dyadic rational sides $u$ for which the interiors in \eqref{bandspan} cover $[1/B,B]$. Such a finite choice exists by density of the dyadic rationals and compactness. The list may include extra entries and repeated sides, each with its own grid, provided the list for each $B$ is finite. Every prescribed diameter therefore occurs at unbounded values of $B$.

\subsection{Choice of occurrences and proof of Theorem~\ref{bandmain}}

Choose one main stage at each sufficiently large depth $D$, all the auxiliary stages just specified and infinitely many marked main stages of one fixed sufficiently large depth $D_*$. The marked stages will distinguish analytical classes. They have their own grids. Enumerate these entries, one fresh entry per round, with phase subdivisions $L$ tending to infinity. The constants in the estimates for the main stages are independent of $D_*$.

Maintain disjoint grid intervals $[h_*,H]$ and impose an additional gap only between main occurrences, including marked ones. If a main occurrence of side $u$ has normalized shortest full-parent box side $\delta$ and $v<u$ is any other main side, require
\begin{equation*}\tag{6.j}\label{bandgap}
                         v<u\delta/(32\sqrt d).
\end{equation*}
Main sides are distinct. Use the individual horizontal cells for the description of the full parents, so that $\delta=1/m$. No lower bound on the box sides in the subsets \eqref{bandvariants} is needed.

At round $n$ take the fresh main side, if applicable, reciprocal to a power of two, below $2^{-n}/(8\sqrt d)$ and sufficiently small for \eqref{bandgap} against every earlier main side. A fresh auxiliary side is already prescribed. A fresh entry of either kind uses a new grid, even if the same depth or physical size has appeared earlier. In either case take $H\le u$ below all earlier fine grid lengths and then choose the stage as above. Keep the resulting list and append two copies of it at common factors $\tau_n<2^{-n}$ and $\Lambda_n>2^n$, both powers of two. Scale all physical lengths in a copy by its factor, including $h_*,\Delta,H$. Take the first copy so small and the second so large that their grid intervals are wholly below and above the previous range, respectively, and \eqref{bandgap} holds across copies. Require all main sides in the first copy below $2^{-n}/(8\sqrt d)$ and all main members of the second copy to have diameter above $2^n$. For the last requirement it suffices to make the scaled cell length exceed $2^n$ for each main entry, since each nonempty parent contains a whole cell times its transverse cube and the variants have the same diameter. Thus only finitely many conditions on the factors are needed, even with infinitely many variants. In particular every main occurrence of side greater than one, called large, has diameter above one for each parent and its variants. Only finitely many large main occurrences can enter a given bounded upper cutoff. Each occurrence is regarded as a separate stage of Lemma~\ref{bandordinary}. In particular every copy has its own grid interval and the local comparison is unchanged by simultaneous scaling. Each finite list of occurrences has arbitrarily contracted and enlarged copies.

\smallskip\noindent\emph{Families and pointwise equality.}
Use all translations at each occurrence. All three bases include all ordinary cubes at all sizes, all auxiliary parents and their indicated subregions, and all main variants \eqref{bandvariants}, including those at marked occurrences. At unmarked main occurrences include the full parents in $\B_-$, include them in $\B_+$ only at large occurrences, and do not separately adjoin them to $\B_0$. This rule concerns the addition of full parents. Every admissible variant remains included even if it coincides with a parent, as can happen at level $i=D$ where a label participates in only one column. For an arbitrary subset of the marked indices include its full parents in all three bases at every copy of those indices. These rules preserve recurrence of $\B_0$ and $\B_-$. Large copies of every finite list in $\B_-$ occur in $\B_+$.

Lemma~\ref{bandrecover} applies at each occurrence, with the translation and scale undone, and gives exactly the same observing point and diameter on restoring them. Testing all thresholds in $(0,1)$ proves \eqref{bandidentity} for every choice of marked indices, including comparisons between different choices. Since $\B_-$ has both small and large copies of every finite list, scaling finite active lists together with their inputs proves \eqref{exacteq} for $\B_-$ by open exhaustion. The pointwise equality just proved gives the same identities for the other two bases.

\smallskip\noindent\emph{Uniform upper coefficient.}
It suffices to bound the unrestricted halo. First omit main depths below $D_0>D_*$ and auxiliary parameters $B<B_0$ for fixed large $D_0,B_0$. Their joint contribution, including all repetitions, is $O_{D_0,B_0,d}(t)$ by cube comparison, since their volume fractions are uniformly bounded below. The same holds for ordinary cubes. The finitely many remaining initial entries with $L<L_0$ and all their copies are handled in the same way. These omissions concern the original indices of occurrences.

Put $\alpha=\max(D_0^{-1},4/B_0)$. Each remaining active region has a full parent of volume at most $(1-\alpha)^{-1}$ times its volume. Fix $0<\eta<1/2$. Either the ordinary part of that parent has integral of $\ind_E$ above $(1-\eta)(1-\alpha)|R|/t$, with $R$ now denoting the physical parent, or the rare part has integral above $\eta(1-\alpha)|R|/t$. For the first class use Lemma~\ref{bandordinary} with $s=t/((1-\eta)(1-\alpha))$. This controls the entire union of its parents.

For the second class use full main parents only. In a finite list process them by decreasing side and retain those disjoint from strictly larger retained parents. At a given occurrence Lemma~\ref{rarecost} and the transverse block argument of \eqref{stage17} give a bound
\[
           C_{d,\eta}D_0^{-1/2}t\ell(t)|E\cap V|
\]
for the retained parent union $V$ there, since $\alpha\le1/2$. The unions are disjoint across occurrences. The skipped parents cost a bounded enlargement factor by \eqref{bandgap} and the coordinate integration used in Section~\ref{coincidence}. Consequently
\[
 \limsup_{t\to\infty}\frac{\Phi_{(0,\infty)}(t)}{t\ell(t)}
 \le\frac{2^{d-1}(2+1/L_0)}{(1-\eta)(1-\alpha)}
                          +C_{d,\eta}D_0^{-1/2}.
\]
Let $D_0,B_0,L_0\to\infty$ and then $\eta\downarrow0$. This proves the sharp upper bound. It gives finiteness at every height by monotonicity, and hence density, since the bases contain all cubes.

\smallskip\noindent\emph{Lower coefficient at a single diameter.}
Fix $r>0$. By \eqref{bandspan} the family at diameter $r$ contains shapes $S$ with $|S-S|/|S|$ arbitrarily large. For any one such $S$ test on a cube centered at zero of volume $(1+\epsilon)|S|/t$. For every $y\in S$, the translate $S-y$ contains this cube for all sufficiently large $t$. In particular each point of $S-S$ belongs to the output eventually, with a starting height that may depend on the point. Thus the lower limit of the output measure is at least $|S-S|$ by Fatou's lemma. This proves
\[
        \liminf_{t\to\infty}\Phi_{\{r\}}(t)/t
             \ge |S-S|/((1+\epsilon)|S|).
\]
The fixed-diameter family therefore fails weak type $(1,1)$. To apply Theorem~\ref{sharpcoefficient}, adjoin all ordinary cubes to it. The resulting translation-invariant basis has finite halo, still fails weak type $(1,1)$ and has halo bounded by $\Phi_{\{r\}}(t)+O_d(t)$. Subtracting this linear term gives normalized lower limit at least $2^d$ at diameter $r$ alone. Inclusion now gives the asserted equivalent for every nonempty $I$. In fact the convergence is uniform in $I$. To see this, fix the tolerance in Lemma~\ref{common18} and the two small parameters of Lemma~\ref{multicopy}. In that proof $c,n,b$ can be chosen independently of $r$. The lists in \eqref{translist} may depend on $r$ and $k$, but the heights $t_k$ and the lower estimates at those heights do not. Thinning between successive heights and subtracting the common cube bound $O_d(t)$ therefore give the same lower limit for $\inf_{r>0}\Phi_{\{r\}}(t)/(t\ell(t))$ after sending the tolerances to zero. The unrestricted upper bound is already uniform.

\smallskip\noindent\emph{Differentiation.}
The common native cost is comparable to $w$ globally. For $\B_0$ and $f\ge0$ we claim
\[
                |\{M_{\B_0}f>1\}|\lesssim_{d,D_*}\int w(f).
\]
Cubes and full marked parents have a linear bound. On auxiliary regions and main variants the parent volume fraction retained exceeds $1/2$. For an active region either the parent's ordinary integral exceeds one quarter of the parent volume or the rare integral on the actual subset does. In the former case Lemma~\ref{bandordinary} applies with $\eta=1/4$. In the latter use the same disjoint selection on full main parents, retaining an active variant for each retained parent. Apply Lemma~\ref{bandrare} at each occurrence and sum over the disjoint parent unions. This proves the claim. When no full marked parents are separately adjoined the constant is independent of $D_*$. The same estimate holds for $\B_+$ at each finite upper cutoff with a cutoff-dependent constant by the finiteness of contributing large main occurrences. 

Here are details of the differentiation conclusions, to specify the separation proved by this construction. The averages of bounded truncations converge almost everywhere for a density basis by uniform approximation by simple functions. For a native $f$, apply the modular bound at any fixed threshold $\theta>0$ to the remainder $|f|\ind_{\{|f|>M\}}/\theta$. Its $w$-integral tends to zero since $w(s/\theta)\le C_\theta w(s)$. Let $M\to\infty$ and then $\theta\downarrow0$ through a countable sequence. This proves differentiation for $\B_0$ and also for $\B_+$, whose additional large main parents all have diameter greater than one.

For $\B_-$ take the input from the end of the proof of Theorem~\ref{sharpcoefficient} on the fresh unmarked stage of depth $D$,
\[
      g_D=\sum_{j=1}^{J}\frac{e^{X_j}}{\sqrt D\,J W_j}
                         \ind_{E_j\times(0,1)^{d-1}} .
\]
Its $w$-integral is bounded uniformly and its average on every full label is at least $c\sqrt D$ for a fixed $c>0$. Indeed each height $H_j$ has $\ell(H_j)\lesssim\sqrt D W_j$ and the corresponding type occupies at most $2e^{-X_j}$. At level $i$ the $J/2^i$ participating columns each contribute at least a constant times $D2^i/(\sqrt D\,J)$ to the average. The labels cover the unit cube off grid faces. Tile the unit cube at the fresh reciprocal-integer size, repeating $g_D$ rescaled in each tile and extending by zero. The resulting $G_D$ has the same cost and the same lower averages on the rescaled full parents.

Choose increasing depths $D(q)$ with witnessing diameters below $1/q$ and $\alpha_q=2q/(c\sqrt{D(q)})\le2^{-q}$. Cover the null union of all omitted faces by open $O_q\subset(-1,2)^d$ with $w(q)|O_q|<2^{-q}$. Then
\[
 f=\sup_{q\ge1}\max\{\alpha_q G_{D(q)},q\ind_{O_q}\}
\]
has finite $w$-integral by $w(\alpha s)\le\alpha w(s)$ for $0\le\alpha\le1$ and summation. Redefine any infinite values on a null set. Off the faces the indicated full parents give averages at least $2q$ and on the faces arbitrarily small cubes in $O_q$ give averages at least $q$. Thus this same compactly supported native function differentiates almost everywhere for the first two bases and has infinite upper derivative throughout $[0,1]^d$ for the third. There is no conflict with \eqref{bandidentity}. The recovering subset in Lemma~\ref{bandrecover} may depend on the particular indicator, threshold and point. It need not recover all level sets of $f$ simultaneously.

\smallskip\noindent\emph{Energy and multiplicity of classes.}
The proof of Corollary~\ref{many19} applies directly. Indeed for any $a,\rho>0$ the tiled list gives $\en_{\B_-}(a,\rho)\ge c\sqrt D-C/a$ at every sufficiently large depth. The enlarged copies in $\B_+$ transfer the unrestricted energy. The two modular estimates just proved give the positive energy limits by \eqref{identity}. In particular $\B_+$ cannot be recurrent.

To see that the marked choices are distinguishable, take $D_*$ large enough for the following test. For a differing marked index use its fresh side $v$, cutoff $2\sqrt d\,v$ and the main input from Section~\ref{optimaltrans} at this depth, scaled to $(0,v)^d$ and zero elsewhere. Call it $g$. We have $\int w(g)\le C v^d$, and the full labels yield averages at least $c\sqrt{D_*}$ almost everywhere in the cube. For the common family with no full main parents separately adjoined, the preceding uniform estimate applied to $2g/(c\sqrt{D_*})$ shows that the points with maximal average above $c\sqrt{D_*}/2$ have measure at most $C'v^d/\sqrt{D_*}$. The constants are independent of the marked depth.

The central halves of the ordinary horizontal cells times the transverse cube have measure at least $v^d/3$ for large $D_*$, since the total rare frequency is at most $2\sum_j e^{-X_j}$. Choose a point there outside this exceptional set. Larger main occurrences exceed the cutoff by \eqref{bandgap}. Smaller ones have diameter below $v/(32m)$, since the full parents may be described by the individual mesh cells of length $1/m$ in normalized coordinates. They cannot connect this point to the rare support of $g$. Thus the choice omitting those full labels has smaller upper extremum at the point. This works within each of the three groups and gives $\cc$ distinct classes in each. The countable approximation and relative puncture arguments of Corollary~\ref{many19} apply unchanged. In particular, diameter is preserved exactly under completion, and translations approximating added observation points preserve that same diameter. To keep recurrence, adjoin the chosen relative punctures at all scales of ordinary cubes. This finishes the proof of Theorem~\ref{bandmain}.\hfill$\square$

\begin{remark}
The equality in \eqref{bandidentity} holds for each individual input set. The common finite-height function is indexed by $I$. The distinction is substantive. The companion paper \cite{paperthree} shows that equality of the single-diameter and unrestricted constants fails for admissible choices here, even with asymptotically exact label frequencies, and obtains that stronger equality by changing the auxiliary stages. The freedom to use arbitrarily many boxes in \eqref{bandvariants} is important. Indeed, if at a fixed point and diameter both sets of normalized averaging kernels were relatively compact in $L^1$, equality on all indicators would imply equality on all bounded nonnegative inputs there. After normalizing the input to $[0,1]$, choose indicators with the same integrals on the cells of successively finer dyadic partitions of an enclosing cube. The integrals against each $L^1$ kernel converge by approximation by step functions, uniformly on compact sets by finite nets. Taking suprema proves the assertion. If this held at all diameters, taking the supremum over diameters below each cutoff would contradict the marked tests above.
\end{remark}

\begin{corollary}[Prescribing the coefficient on every nonempty restriction]\label{bandK}
Theorem~\ref{bandmain} holds with any prescribed $K\ge2^d$ in the equivalent for $\Phi_I$.
\end{corollary}
\begin{proof}
For $b=K/2^d>1$ adjoin to every member $R$ all finite unions of open boxes $S\subset R$ with $\diam S=\diam R$ and $|S|>|R|/b$. Denote the enlarged family by $\widetilde\B$. For each $I$,
\[
 M_{\widetilde\B,I}\ind_E=\min\{1,bM_{\B,I}\ind_E\},
 \qquad \Phi_{\widetilde\B,I}(t)=\Phi_{\B,I}(bt)\quad(t>1).
\]
The upper bound follows by volume comparison. If a parent is active at $1/(bt)$, the subset argument in Section~\ref{coincidence} gives strict activity at $1/t$. Append arbitrarily small neighborhoods of the observing point and a diametric pair in the closure, intersecting with the parent as in Lemma~\ref{bandrecover}. This proves the identities.

The new native cost is still comparable to $w$. All general averages of absolute values are bounded by $b$ times the corresponding parent averages. Thus the modular bounds persist, as does divergence by inclusion. Contraction and enlargement of parent lists carry their subsets along. The energy proof is unchanged. Choose the marked depth large enough depending on $b$ and apply the exceptional-set estimate at threshold $c\sqrt{D_*}/(2b)$ for the original common family. The same test distinguishes the choices because every new subset lies inside its parent and has the same diameter. In particular, smaller main parents still cannot connect the chosen point to the rare support, and larger parents remain outside the cutoff. Completion and puncturing may be performed after this enlargement.
\end{proof}

\appendix
\linespread{0.965}\selectfont
\section{Weighted cylinders with arbitrarily slow excess over linear growth}\label{weighted}

On the fair binary sequence space use prefix cylinders with their conditional probability. Write $\mu$ for the product probability and $\mu_I$ for its conditional law on a cylinder $I$. The remaining bits specify a uniform coordinate $s\in(0,1)$ up to null sets. Every point of a cylinder can use its ordinary average and any designated average against a probability density in $s$. The differentiation limit is over depths tending to infinity. The next examples use these weighted observations. Their input measures need not be uniform restrictions to observation sets. For each chosen set of depths, the maximal function is the supremum of the available averages of the absolute input over cylinders containing the observing point. The halo uses the same strict threshold and normalization as in the introduction, with $\mu$ in place of volume. A native input has finite $\int\Phi(|f|)\,d\mu$ for the global halo. A tail consists of all depths at least a given nonnegative integer.

\begin{theorem}\label{weightedpair}
For any positive $\omega(t)\to\infty$ two such systems have the same indicator constants at every depth and on every tail of depths. Their common global halo satisfies
\[
 \Phi(t)/t\longrightarrow\infty,\qquad
 \Phi(t)=o(t\omega(t)),\qquad \Phi(t)\lesssim t(1+\log t)\quad(t>1).
\]
Both differentiate bounded functions. One differentiates all of $L^1$. The other has a nonnegative native input with infinite upper derivative everywhere. All individual densities are positive bounded step functions.
\end{theorem}
\begin{proof}
Let $w>0$ be decreasing in the weak sense on $(0,1)$ with integral one. Put $H(s)=\int_0^s w$ and $\Phi(t)=1/H^{-1}(1/t)$ for $t>1$, extending by the identity below. If $d_i$ is the average of $w$ on a fine dyadic partition, its primitive $H_i$ satisfies $s\le H_i(s)\le H(s)$ by concavity. Let the meshes tend to zero so $H_i\to H$ uniformly. At depth $i\ge1$ give the additional density $d_i$ to all cylinders in the first system and only to the all-zero prefix in the second. At depth zero use only ordinary averaging.

At threshold $0<\alpha<1$ the exact constants are $1/H_i^{-1}(\alpha)$ at depth $i\ge1$, $1/\alpha$ at depth zero and $1/H^{-1}(\alpha)$ on each tail. Indeed on any active cylinder the input fraction $s$ satisfies $H_i(s)>\alpha$ by decreasing rearrangement, and maximal active cylinders are disjoint. Initial segments in one weighted cylinder attain the bounds in the limit. For tails let $i\to\infty$ and use $H_i^{-1}(\alpha)\to H^{-1}(\alpha)$, which follows from uniform convergence and strict increase of $H$. Finite cylinder unions differentiate exactly at every sufficiently large depth. Approximating an indicator in measure by these unions and applying the halo bound to the symmetric difference proves density. Uniform simple approximation gives differentiation of every bounded function. The all-zero prefixes eventually miss every point except one, so ordinary cylinder differentiation gives the $L^1$ assertion there. Indeed, the ordinary averages have weak $(1,1)$ constant one by disjointness of the maximal active cylinders. Approximation in $L^1$ by functions of finitely many initial bits then proves convergence.

We now choose $w$. Replace $\omega$ by an eventually nondecreasing divergent minorant. Fix $p>1$, $a=1/p$, and lengths $L_j\ge 2$ tending to infinity, each satisfying $p\log L_j<L_j/2$, and with $\sum L_j^{1-p}<\infty$. Choose disjoint successive intervals $[X_j,X_j+L_j]$ so far out that
\[
 \min\{\sqrt{\omega(ae^{aX_j})},1+\log(ae^{aX_j})\}
 \ge\exp\big((1-a)\textstyle\sum_{i\le j} L_i\big).
\]
For their union $D$ put $Q(x)=\exp((1-a)|[0,x]\cap D|)$ and $w(e^{-x})=Q(x)/Z$, where $Z$ normalizes the integral. Since $Q(x+u)/Q(x)\in[1,e^{(1-a)u}]$ for $u\ge0$, we have $1\le Z\le1/a$ and
\[
 a Z e^x/Q(x)\le T(x):=1/H(e^{-x})\le Z e^x/Q(x),\qquad
 \Phi(T(x))=e^x .
\]
In particular $T(x)\ge ae^{ax}$ and
\[
 \frac{Q(x)}{Z}\le\frac{\Phi(T(x))}{T(x)}\le\frac{Q(x)}{aZ}.
\]
For $X_j\le x<X_{j+1}$, the gap condition bounds $Q(x)$ by both $\sqrt{\omega(T(x))}$ and $1+\log T(x)$. Since $Q(x)\to\infty$ and $T$ increases continuously onto $[1,\infty)$, these bounds prove all three growth claims at infinity. A fixed constant covers the bounded initial range of the logarithmic estimate. Also $\Phi(t)/t$ is nondecreasing by concavity of $H$. To record the doubling constant, put $I(x)=\int_0^\infty e^{-u}Q(x+u)/Q(x)\,du$. Then $1\le I(x)\le1/a$, $T(x)=Ze^x/(Q(x)I(x))$ and $(\log T)'(x)=1/I(x)\ge a$. Thus $\Phi(2t)\le2^p\Phi(t)$ for $t\ge1$. In fact the selected gaps imply
\[
 \frac{\Phi(T(X_j))}{T(X_j)(1+\log T(X_j))}
 \le \frac{\exp(-(1-a)L_j)}{a Z}\longrightarrow0 ,
\]
since $Q(X_j)=\exp((1-a)\sum_{i<j}L_i)$ and $1+\log T(X_j)\ge\exp((1-a)\sum_{i\le j}L_i)$. These halos cannot be comparable even to the halo of a translation-invariant basis. To see this, put $U_j=(1-a)\sum_{i\le j}L_i$ and $y_j=1+\log T(X_j)\ge e^{U_j}$. Then
\[
 \frac{\Phi(T(X_j))}{T(X_j)}
 \frac{\log y_j}{y_j}
 \le \frac{U_j e^{-(1-a)L_j}}{aZ}
\]
for large $j$, by monotonicity of $(\log y)/y$ there. On the subsequence of new maxima $L_j=\max_{i\le j} L_i$ we have $\sum_{i\le j}L_i\le L_j^p\sum_i L_i^{1-p}$. The displayed ratio tends to zero on this subsequence, whereas $\Phi(t)/t\to\infty$. Theorem~\ref{transgap} excludes both alternatives. The negative example of Theorem~\ref{transbad} has a different sublogarithmic order.

On $X_j+p\log L_j\le x\le X_j+L_j$ put $h(e^{-x})=a Z e^x/(L_j Q(x))$, and put $h=0$ elsewhere. Since $Q$ grows with logarithmic slope $1-a$ on each chosen interval, $h(e^{-x})\le T(x-p\log L_j)$ there. Indeed $Q(x-p\log L_j)=Q(x)L_j^{1-p}$ on this range, and $T(x-p\log L_j)\ge aZe^x/(L_jQ(x))$. Thus $\Phi(h(e^{-x}))\le e^x L_j^{-p}$ there. Integrating with $ds=e^{-x}\,dx$ in decreasing $s$ gives $\int\Phi(h)\le\sum L_j^{1-p}$, while $\int hw=\infty$ since each interval contributes $a(1-p\log L_j/L_j)>a/2$. For each $i$ take the partition so fine that $\int 2^{-i}h d_i>i$. This follows by first truncating $h$, then using $L^1$ convergence to $w$. Replicate $2^{-i}h$ in the relative coordinate on every depth-$i$ cylinder. The supremum of these inputs has cost at most $\sum_i2^{-i}\int\Phi(h)$ by the ratio monotonicity and continuity of $\Phi$. It has averages above $i$ at every point at depth $i$ in the first system. Redefine null values as needed.
\end{proof}

Now enlarge the first system by allowing every $d_i$ on every cylinder. The global halo stays the same, since $H_i\le H$ bounds every active test and the original tests are retained. Write $f^*$ for the decreasing rearrangement of $|f|$ with respect to $\mu$. For a rearrangement-invariant class, membership depends only on the distribution of $|f|$. The largest such class of integrable functions differentiated by this enlarged system is
$\{f:\int_0^1 f^*w<\infty\}$. Indeed on each cylinder $I$ the absolute averages are bounded by $\int_0^\infty H(\mu_I\{|f|>u\})\,du$, by the decreasing rearrangement bound at every level set. For the disjoint maximal active cylinders $I$, concavity with unused mass at zero gives
\[
 \sum_I\mu(I) H(\mu_I\{|f|>u\})
 \le H(\mu\{|f|>u\}) .
\]
Integrating in $u$ and using the layer-cake formula yields $\lambda\mu\{Mf>\lambda\}\le\int_0^1 f^*w$. The rearrangement of $(|f|-M)_+$ is $(f^*-M)_+$ almost everywhere, whose pairing with $w$ tends to zero by dominated convergence whenever $\int f^* w<\infty$. Apply the maximal estimate to this error and use differentiation of bounded truncations. Conversely for decreasing integrable $h_0\ge0$ with $\int h_0w=\infty$, replicate $h_0(2^i s)$ at depth $i\ge1$, extending $h_0$ by zero. Its pairing with $w$ is at least $2^{-i}\int h_0w=\infty$ by monotonicity of $w$, hence the available averages are unbounded by truncation and convergence of $d_j$. The supremum $v$ of the replicas satisfies $v^*\le h_0$ almost everywhere. Indeed at every level $u\ge0$ the $i$th replica has superlevel measure $2^{-i}|\{h_0>u\}|$, and $\sum_{i\ge1}2^{-i}=1$. Ranking by decreasing $v$ and splitting ties uniformly on positive-measure level sets gives a uniform variable $U$ with $v=v^*(U)$ almost everywhere. Since $h_0(U)\ge v^*(U)=v$ almost everywhere, its available averages are unbounded at every positive depth on each cylinder. Thus $h_0(U)$ is an equimeasurable divergent realization.

\begin{theorem}[Ordinary averages without invariance]\label{ordinaryslow}
Let $\Phi$ be the common halo constructed in Theorem~\ref{weightedpair} with parameter $a=1/p$. There is a Busemann--Feller density basis $\B$ of finite unions of open intervals on $\R$, without translation or dilation invariance, such that
\[
 \Phi(t)\le\Phi_\B(t)\le\Phi(t)+(2+1/a)t\qquad(t>1).
\]
In particular $\Phi_\B(t)/\Phi(t)\to1$. A compactly supported nonnegative function of finite native integral has infinite upper derivative everywhere on $[0,1]$.
\end{theorem}
\begin{proof}
Use $w,H,d_i,H_i,h$ from Theorem~\ref{weightedpair}. At stage $i\ge1$ let $d_{i,l}$ be the value of $d_i$ on the dyadic partition interval $I_l$, write $m_l=\lceil2^i d_{i,l}\rceil$, and put
\[
 c=\sum_l m_l|I_l|,\qquad b_i|_{I_l}=m_l/c,\qquad B_i(s)=\int_0^s b_i .
\]
Writing $m_l=2^i d_{i,l}+r_l$, $0\le r_l<1$, gives $c=2^i+\sum_l r_l|I_l|$. Thus $2^i\le c\le 2^i+1$, $d_i/2\le b_i\le d_i+1/c$, $B_i(s)\le H(s)+s/c$, and $\|B_i-H\|_\infty\to0$ since $\|b_i-d_i\|_1\le 2/c$. The function $b_i$ is nonincreasing.

Choose an integer $N>\max_l m_l$. Divide each $I_l$ into $N$ equal open cells numbered $0,\ldots,N-1$, ignoring endpoints. Cell $r$ carries the $m_l$ consecutive labels $r,r+1,\ldots,r+m_l-1$ modulo $N$. For each label $j$ let $R_j$ be the union of its cells. All cells are covered, $|R_j\cap I_l|=m_l|I_l|/N$ and $|R_j|=c/N$.

\emph{A local halo estimate.}
For input $\ind_E$ take the nonempty set $S$ of labels with average above $1/t$, and let $U=\bigcup_{j\in S}R_j$. In cyclic order let $g_j$ be the distance in steps from the preceding active label to $j$, taking $N$ for a singleton. Put
\[
 D=\sum_{j\in S}\min(g_j,c),\qquad
 \pi_j=\min(g_j,c)/D,\qquad
 F=\sum_{j\in S}\pi_j\ind_{R_j}/|R_j|.
\]
A cell $r$ is covered precisely when the first active label encountered from $r$ in the forward cyclic order, including $r$ itself, is at distance at most $m_l-1$. This test also covers a gap crossing zero. In the gap following the preceding active label and ending at $j$ exactly $\min(g_j,m_l)$ cells are covered. Concavity of $z\mapsto\min(g_j,z)$ and $\sum_l |I_l|=1$ give
\[
 |U|=\frac1N\sum_{j\in S}\sum_l |I_l|\min(g_j,m_l)\le D/N.
\]
Lift the $m_l<N$ consecutive labels carried by a cell to an integer interval of that length. The truncated gaps for the active labels sum to at most $c+m_l-1$. The first contributes at most $c$ and all subsequent untruncated gaps telescope over at most $m_l-1$ steps. Thus on $I_l$ one has $F\le(N/D)(b_i+1-1/c)$ and $\int_{I_l}F=(m_l/c)|I_l|$.

Put $e_l=|E\cap U\cap I_l|$ and $z=|E\cap U|/|U|$. By the last two bounds and decreasing rearrangement,
\[
 \frac1t<\int_E F
 \le\sum_l\left(\frac{m_l}{c}\min\{|I_l|,Ne_l/D\}+(1-1/c)Ne_l/D\right)
 \le B_i(z)+(1-1/c)z\le H(z)+z .
\]
To verify the rearrangement step, set $y_l=Ne_l/D$. On $I_l$ use the smaller of the total stratum mass and the pointwise bound integrated on $E\cap U\cap I_l$, and apply $\min(a,b+c)\le\min(a,b)+c$ for $c\ge0$. We have $\sum_l y_l=N z|U|/D\le z$. Choose subsets of $I_l$ of length $\min(|I_l|,y_l)$. Their union has length at most $z$, so its $b_i$-integral is at most $B_i(z)$ by monotonicity. For $u=H^{-1}(1/t)$ the case $z\ge u$ gives $1/z\le\Phi(t)$. If $z<u$, then $(u-z)w(u)\le H(u)-H(z)<z$. Since $H(u)\le u w(u)/a$ by the estimate for $I(x)$ in Theorem~\ref{weightedpair}, we get
\[
 \frac{1}{z}\le\frac1u+\frac{1}{uw(u)}\le\Phi(t)+t/a.
\]

\emph{Nested patterns.}
Start with $(0,1)$ as the stage-one parent. In each parent use the affine image of the pattern above and take all its individual cells as the next parents. Include the regions from all stages and all bounded open intervals on $\R$. Every label meets every stratum and misses at least one cell in each. Taking at least two strata, the use of open cell interiors makes each label region disconnected. Such regions occur only within $(0,1)$, so the family lacks both invariances. Process the stages in increasing order, skipping every parent already covered by an earlier active union. Each later parent is either contained in or disjoint from each earlier region. Thus the retained active unions are disjoint and together contain every active pattern region. Sum the local estimates and use the uncentered interval bound $2t|E|$ for the ordinary intervals. Indeed, for a parent $J$, the normalized estimate gives $|U_J|\le(\Phi(t)+t/a)|E\cap U_J|$ in physical coordinates. Disjointness allows summation over countably many retained unions with each input point charged at most once. This proves the upper bound and density by Appendix~\ref{dual}, using only the implication from finite halos to density.

For the lower bound take $H^{-1}(1/t)<s<1$ and partition endpoints $s_i\to s$. In one parent the initial segment of relative length $s_i$ has average $B_i(s_i)\to H(s)>1/t$ on every label. The labels cover the parent up to endpoints. Let $s\downarrow H^{-1}(1/t)$.

\emph{Divergence.}
In each cell of $I_l$ place a copy of $2^{-i}h|_{I_l}$ compressed linearly onto that cell. Across the $N$ cells of each stratum, the $N$ compression factors $1/N$ sum to one. This preserves the distribution of $2^{-i}h$ on the unit pattern. Every label has average $2^{-i}\int h b_i\ge2^{-i-1}\int h d_i>i/2$. Repeat this input in relative coordinates on every stage-$i$ parent, extending by zero elsewhere. Its $\Phi$-integral is at most $2^{-i}\int\Phi(h)$. Each child has at most half its parent's length. The supremum over stages therefore has infinite upper derivative off the countable set of endpoints in $[0,1]$. Include also $i\ind_{O_i}$ in the supremum for each $i$, where $O_i\subset(-1,2)$ is open, contains all endpoints and satisfies $|O_i|\Phi(i)<2^{-i}$. Ordinary intervals give divergence there. By continuity and monotonicity the $\Phi$-cost of the supremum is at most the sum of the costs. Since $\Phi_\B\lesssim_a\Phi$, redefining infinite values on a null set finishes the proof.
\end{proof}

\section{Finite duality and local differentiation error}\label{dual}

We give the finite mixture and error arguments of \cite{paperone} here for completeness. The cost throughout uses the unrestricted halo.

Write $\Phi=\Phi_\B$ and assume $\Phi(t)<\infty$ at each finite argument.
Testing a single region on subsets of relative measure tending down to $1/t$ shows $\Phi(t)\ge t$. Finiteness implies density. Indeed, approximate a bounded measurable set in measure by a finite union of boxes. Off their boundaries and the symmetric difference, an error above $\eps$ requires a maximal average of the difference indicator above $\eps$. The halo bounds this exceptional measure by a constant times the approximation error. Localize to remove boundedness. Uniform simple approximation now gives differentiation of bounded functions. Conversely, a density basis closed under all translations and positive dilations has finite halo at each finite argument. If $\Phi(t)=\infty$ at some $t>1$, finite subunions give indicator tests above $1/t$ at arbitrarily small relative cost in measure. Restrict each input to its active union and contract each list, together with this input, into the unit cube at diameter below $1/j$. If the contracted active union has volume $u_j>0$, take $\lceil 2^d(j+1)/u_j\rceil$ independent translations uniform on $[-1,1]^d$. Each point of the unit cube is covered by each trial with probability $u_j/2^d$, so a choice misses measure at most $2e^{-j-1}$. The total measure of the corresponding translated inputs is bounded by $(2^d(j+1)+1)$ times the original input-to-output ratio. For $j\ge1$ choose these ratios small enough that the sum of these bounds is below $1/2$. Almost every point is covered eventually. The union of the input sets then contradicts density on a set of positive measure in its complement.

For a nonempty finite list $\F=(R_i)$ put
\[
 U=\bigcup_i R_i,\quad d\nu=\ind_U\,dx/|U|,\quad
 g_i=\frac{|U|}{|R_i|}\ind_{R_i},\qquad g_\pi=\sum_i\pi_i g_i ,
\]
where $\pi$ ranges over probability vectors. Thus $\int h g_i\,d\nu=\av_{R_i}h$.
Set $\Psi(v)=\sup_{t\ge0}(vt-\Phi(t))$ and, for $a>0$, define
\begin{equation}\label{energy}
 e_\F(a)=\min_\pi\frac1a\int\Psi(ag_\pi)\,d\nu,\qquad
 \en(a,\rho)=\sup_{\F:\,\max_i\diam R_i<\rho}e_\F(a),\qquad
 \en(a)=\en(a,\infty).
\end{equation}
The minimum exists by lower semicontinuity. The energies increase weakly with $a$ since $\Psi$ is convex with $\Psi(0)=0$. We allow infinite values.

\begin{lemma}[Exact finite duality]\label{finite}
Without convexity or continuity of $\Phi$,
\begin{equation}\label{identity}
 e_\F(a)=\sup_{h\ge0\ {\rm simple\ on}\ U}
 \left(\min_i\av_{R_i}h-\frac1a\int\Phi(h)\,d\nu\right).
\end{equation}
In particular, if $0<b<e_\F(a)$, there is such an $h$ with minimum average $b$ and $\int\Phi(h)\,d\nu<ab$.
\end{lemma}
\begin{proof}
The upper bound on the supremum is Fenchel's inequality. On the finite partition by membership in the $R_i$, the integral on the left before minimization is a supremum of affine payoffs in $\pi$, one for each choice of a height on each atom. For $b<e_\F(a)$ the open sets where these payoffs exceed $b$ cover the simplex. Take a finite subcover. There is a lottery over these choices whose expected payoff exceeds $b$ against each $i$. To see this, let $K$ be the convex hull of their vectors of payoffs against the pure indices. The maximum of the finitely many affine payoffs has minimum strictly above $b$ on the compact simplex. Choose $b'$ strictly between $b$ and this minimum. If $K$ missed the closed orthant $H=\{z:z_i\ge b'\}$, take nearest points $y\in K$, $z\in H$. Then $v=z-y$ is nonzero with $v_i=(b'-y_i)_+$, and $v\cdot(x-y)\le0$ for all $x\in K$ by varying $y$ along segments. Normalizing $v$ to have sum one would give a probability vector against which every payoff is below $b'$, a contradiction. A point in $K\cap H$ gives the lottery. Split every atom in the lottery proportions and assign the corresponding heights. By nonatomicity this realizes all the expected averages and the expected cost exactly, proving \eqref{identity}. If $m$ is the resulting minimum average and $b>0$, retain a fraction $b/m$ of each height in each atom and put zero elsewhere. The new cost is less than $(b/m)a(m-b)<ab$.
\end{proof}

Call a translation-invariant basis \emph{recurrent} if each finite list can be contracted by a common arbitrarily small positive factor into the basis. Closure under all translations and positive dilations implies recurrence. In the next result the cost uses the global halo at every diameter cutoff.

\begin{theorem}[Local error and the gap at one]\label{gap}
Let $\B$ be translation invariant with finite halo at every finite argument. For $Q_0=(0,1)^d$,
\begin{equation}\label{error}
 L_\B:=\inf_{a,\rho>0}\en(a,\rho)=
 \max_{\substack{f\ge0\ {\rm compactly\ supported}\\ \int\Phi(f)<\infty}}
 \esssup_{x\in Q_0}\big(\oD_\B f(x)-f(x)\big).
\end{equation}
The basis is positive exactly when $L_\B=0$. For a doubling halo, $L_\B$ is zero or infinity. In the latter case one function has infinite upper derivative almost everywhere on $Q_0$.

Under recurrence, positivity is equivalent to $\en(a)<1$ at some $a>0$. In this case $\Phi$ is doubling, $\en(a)\to0$ as $a\downarrow0$, and
\begin{equation}\label{weak}
 |\{M_\B f>\lambda\}|\le C\int_{\R^d}\Phi(|f|/\lambda)\qquad(\lambda>0).
\end{equation}
For a recurrent negative basis $\en(a)\ge1$ for every $a>0$, and $\en(a)=\infty$ at every argument if $\Phi$ is doubling.
\end{theorem}
\begin{proof}
If $\en(a,\rho)<c<\theta$, pairing with a minimizing mixture on any list of regions of diameter below $\rho$ with averages of $h\ge0$ above $\theta$ gives
\begin{equation}\label{pair}
 a(\theta-c)|U|\le\int_U\Phi(h).
\end{equation}
Open superlevel sets can be exhausted in measure by finite subunions. Apply \eqref{pair} to $h=f\ind_{\{f>M\}}$. For $\theta>L_\B$ choose the indicated $a,\rho,c$. The exceptional measure tends to zero as $M\to\infty$. The bounded truncations differentiate, so the upper error is at most $\theta$ almost everywhere and the lower derivative is at least $f$. This proves the upper bound, even without compact support. For finite $L_\B$ take a countable sequence of $\theta$ decreasing to $L_\B$. When $L_\B=0$ split signed or complex inputs into their nonnegative parts.

For the reverse bound let $0<b_j\uparrow L_\B$ strictly, including the case $L_\B=\infty$. The zero case is immediate. For any $\eps_j>0$ choose $a_j>0$ with $a_jb_j<\eps_j$. Since $\en(a_j,1/(j+1))\ge L_\B>b_j$, some list of diameter bound $1/(j+1)$ has $e_\F(a_j)>b_j$. Lemma~\ref{finite} gives a simple input with minimum average $b_j$ and normalized cost below $\eps_j$. Assign each region to one half-open unit lattice cube meeting it. Their group unions lie in the respective triple cubes and have multiplicity at most $3^d$ almost everywhere. Thus the sum of the costs over group unions is at most $3^d\eps_j|U|$ and their volumes sum to at least $|U|$. Some group has cost per unit volume at most $3^d\eps_j$. Translate its cube to $[0,1)^d$ and restrict the input to its union $V\subset[-1,2]^d$. Write $u=|V|$. Erase values at most $1/j$. The averages lose at most $1/j$, and the nonzero set has measure at most $j3^d\eps_j u$.

Take $\lceil4^d(j+2)/u\rceil$ independent translations uniform on $[-2,2]^d$. Each point in $Q_0$ is hit by a given translate of $V$ with probability $u/4^d$. Some choice therefore misses measure at most $2e^{-j-2}$. The maximum of the translated inputs has cost $O_d((j+2)\eps_j)$ and nonzero set of measure $O_d(j(j+2)\eps_j)$. Choose $\eps_j$ so these costs are summable and the latter measures sum to less than $1/2$. The supremum $f$ of the maxima is supported in $[-3,4]^d$. Since $\Phi\ge{\rm id}$, the terms are summable almost everywhere and their positive supremum is attained there. Hence $\int\Phi(f)<\infty$ even for discontinuous $\Phi$, after a null modification. Almost every point of $Q_0$ is covered eventually, so $\oD_\B f\ge L_\B$ there, while $f=0$ on at least half the cube. This proves \eqref{error} and attainment.

Recurrence preserves every normalized incidence partition at arbitrarily small scales, giving $\en(a,\rho)=\en(a)$. If $\en(a)<c<1$, use \eqref{pair} with $\theta=1$ to obtain \eqref{weak}. With $c<\theta<1$ fixed, testing $t\ind_E$ gives
$\Phi(t/\theta)\le\Phi(t)/[a(\theta-c)]$ for $t>1$. Iterate to a factor at least two. For $1/2<t\le1$ use $\Phi(2t)/\Phi(t)\le2\Phi(2)$, and below this range the quotient is two. This gives doubling at all positive arguments. For any doubling constant $D>2$, substitution of $t/2$ in the conjugate yields
\[
 \Psi(2v/D)\le D^{-1}\Psi(v),\qquad
 \en(2a/D,\rho)\le\tfrac12\en(a,\rho).
\]
Iteration from any finite value of $\en(a,\rho)$ gives $L_\B=0$. Hence in the doubling case $L_\B>0$ forces all these energies to be infinite. Under recurrence iteration from a finite unrestricted value gives $\lim_{a\downarrow0}\en(a)=0$ by monotonicity. Conversely $L_\B=0$ under recurrence gives a global value below one.
\end{proof}

\section*{Acknowledgments}
The author conceived the research programme. AI tools assisted with mathematical deductions and manuscript preparation.


\begin{thebibliography}{7}
\bibitem{bblt} P. Balister, B. Bollob\'as, I. Leader and M. Tiba, \href{https://arxiv.org/abs/2309.00103}{\emph{Random Translates in Minkowski Sums}}, arXiv:2309.00103, 2023.
\bibitem{rieszsob} M. Christ, \href{https://arxiv.org/abs/1706.02007}{\emph{A sharpened Riesz--Sobolev inequality}}, arXiv:1706.02007, 2017.
\bibitem{guzman} M. de Guzm\'an, \emph{Differentiation of Integrals in $\mathbb R^n$}, Lecture Notes in Mathematics, vol. 481, Springer, Berlin, 1975.
\bibitem{hagelstein} P. Hagelstein, \href{https://doi.org/10.1515/ans-2023-0157}{Current perspectives on the Halo Conjecture}, \emph{Adv. Nonlinear Stud.} \textbf{25} (2025), 489--501.
\bibitem{petridis} G. Petridis, \href{https://arxiv.org/abs/1101.3507}{\emph{New proofs of Pl\"unnecke-type estimates for product sets in groups}}, arXiv:1101.3507.
\bibitem{paperone} F. Sun, \emph{Beyond the Halo Conjecture: Duality, Cardinality and the Logarithmic Boundary}, companion manuscript.
\bibitem{paperthree} F. Sun, \emph{Beyond the Halo Conjecture: Continuous Common Halos at Every Diameter}, companion manuscript.
\end{thebibliography}
\end{document}